\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,enumitem,booktabs}
\usepackage{mathrsfs,xurl,array,placeins}
\numberwithin{equation}{section}

\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Polynomial parametrization of quadratic Diophantine equations: decision and construction},pdfauthor={Bogdan Grechuk and Ashleigh Ratcliffe},pdfkeywords={quadratic forms, polynomial parametrization, integral points}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}\newcommand{\R}{\mathbb R}
\newcommand{\OO}{\mathcal O}\newcommand{\GL}{\operatorname{GL}}\newcommand{\SL}{\operatorname{SL}}\newcommand{\SO}{\operatorname{SO}}
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\Res}{\operatorname{Res}}
\title{Polynomial parametrization of quadratic Diophantine equations: decision and construction}
\author{Bogdan Grechuk and Ashleigh Ratcliffe}
\date{}
\begin{document}\maketitle
\begin{abstract}
We give an algorithm that, for any polynomial with integer coefficients of degree at most two, decides whether its integer zero set is a finite union of polynomial families with integer coefficients and constructs such families whenever they exist. The main step is a constructive proof that, for every nondegenerate integral quadratic form \(Q\) isotropic over \(\mathbb{Q}\) and every integer \(m\), the integer solutions of \(Q(\mathbf{x})=m\) form a finite union of polynomial families. This proves the nondegenerate case of a result announced without proof by Vaserstein. For fixed \(Q\), the number of parameters in each family is bounded independently of \(m\). The new descent argument treats forms in at least five variables with rational Witt index one. We also settle the previously open cases \(zt-x^2-y^2=1\) and \(zt-x^2-y^2=-1\) by combining Larsen--Nguyen's group parametrization with a classical reduction of binary Hermitian forms, obtaining two and three polynomial families, respectively.
\end{abstract}
\begin{center}\small
\end{center}

\section{Introduction}

What does it mean to solve a \emph{polynomial Diophantine equation}?
This is an equation
\begin{equation}\label{eq:diofgen}
P(x_1,\ldots,x_n)=0
\end{equation}
with integer coefficients, for which we seek all solutions in $\Z^n$.
If there are finitely many solutions, a satisfactory answer is a complete
list, together with a proof of completeness. If there are infinitely
many, the meaning of a complete description is less clear. An algorithm
that merely prints every solution eventually is too weak a requirement:
one can always enumerate integer tuples in order of increasing maximum
absolute coordinate and test the equation. We would like a description
that reveals more of the structure of the solution set.

Grunewald and Segal developed algorithms for quadratic equations that
give considerably more information than enumeration
\cite{GSalg,GS81}. If, after a rational linear change of variables, a variable occurs only in a nonzero linear term, the equation is handled by elementary congruences, including those imposed by the change of variables (Section~\ref{sec:decision}). Otherwise, completing squares and omitting free variables reduces a quadratic equation \eqref{eq:diofgen} to an equation of the form
\[
Q(x_1,\ldots,x_n)=m,
\]
where $Q$ is an integral quadratic form, and $m\in\Z$, with possibly finitely many fixed congruence
restrictions on variables. Classical finiteness results, combined with
Grunewald--Segal's algorithms for generators and orbits
\cite{GS79,GSalg}, yield a description by finitely many initial
solutions and finitely many transformations that preserve the equation,
together with free coordinates or integer scalar multiples where
needed. Appendix~\ref{sec:effective-orbits} gives the effective reduction
used here. One then imposes the congruences and returns to the original
coordinates. We refer to this kind of description as a
\emph{Grunewald--Segal description}.

For example, the equation
\begin{equation}\label{eq:exintro}
y+y^2+z^2=3x^2
\end{equation}
becomes
\begin{equation}\label{eq:exintro2}
Y^2+Z^2=3X^2+1
\end{equation}
under $X=2x$, $Y=2y+1$ and $Z=2z$, with the restrictions that $Y$
is odd and $X,Z$ are even. All integer solutions of
\eqref{eq:exintro2} can be obtained from $(0,1,0)$ by changing signs,
interchanging $Y$ and $Z$, and applying
\[
(X,Y,Z)\longmapsto(2X-Y,\,3X-2Y,\,Z);
\]
see \cite[Proposition~4.27]{GrechukBook}. To check completeness,
use signs and the interchange to arrange $X\ge0$ and $Y\ge Z\ge0$.
When $X>0$, the equation gives $X<Y\le2X$, so the displayed
transformation replaces $X$ by the smaller nonnegative integer
$2X-Y$. Repeating reaches $X=0$, where $Y^2+Z^2=1$.
All operations are reversible. We then retain the required parities
and recover $(x,y,z)=(X/2,(Y-1)/2,Z/2)$.

This is a finite description by generating rules, but such
rules can obscure a much simpler answer. Consider, for example, the Pythagorean equation
\begin{equation}\label{eq:x2y2z2}
x^2+y^2=z^2.
\end{equation}
A nonzero integer tuple is \emph{primitive} if its greatest common divisor is $1$.
Berggren \cite{Berggren1934} showed that all positive primitive
Pythagorean triples with $x$ odd and $y$ even can be obtained from
$(3,4,5)$ by the three transformations
\[
\begin{aligned}
(x,y,z)&\longmapsto
 (x-2y+2z,\,2x-y+2z,\,2x-2y+3z),\\
(x,y,z)&\longmapsto
 (-x+2y+2z,\,-2x+y+2z,\,-2x+2y+3z),\\
(x,y,z)&\longmapsto
 (x+2y+2z,\,2x+y+2z,\,2x+2y+3z).
\end{aligned}
\]
Interchanging the two legs, changing signs, taking common multiples,
and adjoining the solutions with a zero coordinate gives every integer
solution to \eqref{eq:x2y2z2}. Yet the familiar formulas \cite[p.~271]{FV1} provide a more direct description:
\[
\begin{aligned}
(x,y,z)&=\bigl(2uvw,\,u(w^2-v^2),\,u(w^2+v^2)\bigr)
\quad\text{or}\\
&\phantom{={}}\bigl(u(w^2-v^2),\,2uvw,\,u(w^2+v^2)\bigr),
\qquad u,v,w\in\Z.
\end{aligned}
\]
The three parameters are unrestricted, and these two formulas include
all signs and all solutions with a zero coordinate.

These examples suggest a precise goal for solving quadratic equations: seek polynomial formulas in
independent integer parameters when they exist, and otherwise retain
a description by generating rules. We use the following terminology,
as in \cite[p.~980]{Vas}.

\begin{definition}\label{def:polfam}
A subset $S\subseteq\Z^n$ is a \emph{polynomial family} if there are
an integer $N\ge0$ and polynomials $P_1,\ldots,P_n$ with integer
coefficients in $N$ variables such that
\[
S=\{(P_1(t_1,\ldots,t_N),\ldots,P_n(t_1,\ldots,t_N)):
        (t_1,\ldots,t_N)\in\Z^N\}.
\]
The map $\Phi=(P_1,\ldots,P_n):\Z^N\to\Z^n$ is a
\emph{polynomial parametrization} of $S$. Thus every parameter choice
is allowed, and every point of $S$ occurs. We allow $N=0$, with
$\Z^0$ consisting of the empty tuple; this means a constant map
with a one-point image. The empty set is the
union of an empty list of polynomial families. In particular, every finite set is a finite union of polynomial families.
\end{definition}

\begin{samepage}
The discussion above motivates the following problem.

\begin{problem}\label{prob:pol}
Given an integer polynomial $P$ of degree at most two, decide whether
its integer zero set is a finite union of polynomial families. If it
is, construct a finite list of parametrizations, including their
coefficients and numbers of parameters.
\end{problem}
\end{samepage}

For the first example, \eqref{eq:exintro}, the answer is negative
(Remark~\ref{rem:intro-obstruction}), which implies that the description of the integer solution set by
generating rules is justified in this case.

This problem is difficult even for simple equations. For
$xy-zt=1$, the question goes back to Skolem
\cite[p.~23, Bemerkung~1]{Skolem} in 1938 and was later posed by
Beukers \cite[p.~390, CNTA~5.15]{Guy}. Vaserstein proved in 2010
that its full solution set is one polynomial family with $46$
parameters \cite[Theorem~1]{Vas}. The number of parameters is a
substantive issue: Zannier had proved that finitely many families
with only three parameters each cannot cover that solution set
\cite[Theorem~1, p.~153]{Zannier}.

Vaserstein's theorem also gives parametrizations for many other
quadratic equations; see \cite{Vas} and
\cite[Chapter~2]{GrechukBook}. Nevertheless, the existence of
finite polynomial parametrizations for
\begin{equation}\label{eq:introztx2y21}
zt=x^2+y^2\pm1
\end{equation}
was explicitly asked in \cite[Open Question~2.4]{Grechuk} and remained listed as open in \cite[Table~1]{GrechukList}. We settle these cases by combining Larsen--Nguyen's group parametrization with classical reduction; Proposition~\ref{cor:gaussian} gives the resulting formulas.

To state the result that settles Problem \ref{prob:pol}, we first define
the relevant properties of a quadratic form. Its \emph{polar form} is
the function
\[
B_Q(x,y)=Q(x+y)-Q(x)-Q(y),\qquad x,y\in\Q^n.
\]
The form $Q$ is
\emph{nondegenerate} if the only $x\in\Q^n$ satisfying
$B_Q(x,y)=0$ for every $y\in\Q^n$ is $x=0$; otherwise it is
\emph{degenerate}. It is \emph{isotropic over $\Q$} if $Q(x)=0$
for some nonzero $x\in\Q^n$, and \emph{anisotropic over $\Q$}
otherwise. We write
\[
X_m(Q)=\{x\in\Z^n:Q(x)=m\}
\]
for its integer \emph{level set} at $m$.

On p.~982 of \cite{Vas}, Vaserstein states that he will ``show elsewhere'' that the integer solution set, ``for any isotropic quadratic form $Q$, is a finite union of polynomial families.'' The surrounding discussion concerns nonsingular forms. We interpret this assertion in the nondegenerate setting: for degenerate forms, isotropy can come entirely from a direction on which the form vanishes, and the assertion is false in general (Remark~\ref{rem:degenerate-announcement}).
We know of no published proof in the full nondegenerate case. Our main theorem proves that
case constructively. 

\begin{theorem}\label{thm:main}
Let $Q$ be a nondegenerate integral quadratic form isotropic over
$\Q$. For every $m\in\Z$, the set $X_m(Q)$ is a finite union
of polynomial families. These families can be computed from $Q$
and $m$. For fixed $Q$, their numbers of parameters can be bounded
independently of $m$. The number of
families and the coefficients and degrees of their parametrizations
may depend on $Q$ and $m$.
\end{theorem}

The new part of the proof concerns forms in at least five variables
which, after a rational linear change of variables, have the form
$uv+q(z)$ with $q$ anisotropic. Our descent constructs polynomial
families on their levels directly, without a parametrization of the
whole group of integer matrices preserving the form.

The form $Q(x,y,z,t)=zt-x^2-y^2$ is nondegenerate and isotropic, since $Q(0,0,1,0)=0$. Thus Theorem~\ref{thm:main}
applies to both signs in \eqref{eq:introztx2y21}.
In the opposite direction, every polynomial family on a level of an
anisotropic form is constant (Lemma~\ref{lem:anisotropic-families}).
Combining these facts with an explicit treatment of linear terms and
degenerate quadratic parts gives a complete answer to
Problem~\ref{prob:pol}.

\begin{theorem}[Decision and construction]\label{thm:decision}
There is an algorithm that, given an integer polynomial of degree
at most two in any number of variables, decides whether its integer
zero set is a finite union of polynomial families. When the answer
is affirmative, the algorithm outputs a finite list of the polynomial
maps, including their coefficients and numbers of parameters. For
an empty zero set it outputs the empty list.
\end{theorem}

Here and throughout, \emph{effective} or \emph{computable} means
that a specified procedure terminates after finitely many steps and
produces the claimed finite data. We make no assertion about its
running time, and the finite lists of families can be very large. Integer solvability of quadratic equations was proved
decidable by Siegel \cite{Sie72}; our decision procedure uses the
algorithm of Grunewald--Segal \cite{GS81}.

The next proposition gives compact formulas for
\eqref{eq:introztx2y21}. The eight integers appearing in it are
intermediate coordinates with two displayed relations. Immediately
after the proposition we explain how a fixed polynomial substitution
replaces them by unrestricted integer parameters.

\begin{proposition}[Two explicit parametrizations]\label{cor:gaussian}
Choose eight integers $a_j,b_j,c_j,d_j$, $j=1,2$, satisfying
\begin{equation}\label{eq:gaussian-parameters}
\begin{aligned}
a_1d_1-a_2d_2-b_1c_1+b_2c_2&=1,\\
a_1d_2+a_2d_1-b_1c_2-b_2c_1&=0.
\end{aligned}
\end{equation}
For letters $u,v\in\{a,b,c,d\}$, put
\[
N_u=u_1^2+u_2^2,\qquad
D_{uv}=u_1v_1+u_2v_2,\qquad
C_{uv}=u_2v_1-u_1v_2.
\]
Then the integer solution sets have the following exact descriptions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item All solutions of $zt-x^2-y^2=1$ are
\begin{equation}\label{eq:gaussian-plus-explicit}
(x,y,z,t)=\sigma\bigl(D_{ac}+D_{bd},\ C_{ac}+C_{bd},
N_a+N_b,\ N_c+N_d\bigr),\qquad \sigma\in\{1,-1\}.
\end{equation}
\item All solutions of $zt-x^2-y^2=-1$ are
\begin{equation}\label{eq:gaussian-minus-explicit}
\begin{aligned}
x&=e(D_{ad}+D_{bc})+f(C_{bc}-C_{ad})+\eta D_{bd},\\
y&=e(C_{ad}+C_{bc})+f(D_{ad}-D_{bc})+\eta C_{bd},\\
z&=2(eD_{ab}-fC_{ab})+\eta N_b,\\
t&=2(eD_{cd}-fC_{cd})+\eta N_d,
\end{aligned}
\end{equation}
where $(e,f,\eta)\in\{(1,0,0),(0,1,0),(1,0,1)\}$.
\end{enumerate}
For each fixed choice of $\sigma$ or $(e,f,\eta)$, the displayed
set is a polynomial family in the sense of Definition~\ref{def:polfam}.
Thus the two solution sets are unions of two and three polynomial
families, respectively.
\end{proposition}

To interpret the constrained formulas, use the Gaussian integers $\Z[i]$ and the group
\[
\SL_2(\Z[i])=
\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}:
a,b,c,d\in\Z[i],\ ad-bc=1\right\}.
\]
Writing $a=a_1+a_2i$, and likewise for $b,c,d$, identifies
\eqref{eq:gaussian-parameters} with this set of matrices.
Larsen--Nguyen \cite[Theorem~1.9]{LN} prove that this set admits
a single polynomial parametrization over $\Z[i]$: its coordinate
polynomials have Gaussian integer coefficients and its parameters
range independently over $\Z[i]$. Replacing each
Gaussian parameter by its two integer coordinates gives a single
integer-coefficient polynomial map onto the eight constrained
coordinates. Composing it with each displayed formula proves the
polynomial-family assertion. Appendix~\ref{sec:effective-groups}
makes this substitution effective, and Section~\ref{subsec:gaussian}
proves that the formulas attain every solution of the two equations.

\paragraph{Related work and organization.}
The distinction between polynomial formulas with integer coefficients
and rational coefficients taking integer values is relevant to earlier
parametrizations of Pythagorean triples and analogues in more
variables \cite{FV1,FV2}. Frisch \cite{Frisch} showed how fixed
residue substitutions relate the two conventions; we give the version
with congruence restrictions in Section~\ref{sec:denominators}.
Frisch--Lettl \cite{FL} give further parametrizations for
homogeneous quadratic equations in three variables.
Vaserstein's explicit three- and four-variable models
\cite[Examples~5, 7 and~8]{Vas}, and the determinant-level
parametrizations of Gallardo--Vaserstein \cite{GV}, provide further
precedents. 
For real quadratic fields, the constructions use the bounds on
products of elementary matrices of Morgan--Rapinchuk--Sury
\cite{MRS} and Jordan--Zaytman \cite{JZ}; see
Section~\ref{sec:low}.

The proof separates according to the number of variables. After
setting out the notation and the fixed-denominator argument, we treat
five or more variables by a uniform construction in
Sections~\ref{sec:operations}--\ref{sec:complete}. A rational change
of variables puts the form into $uv+q(z)$, where $q$ is a quadratic
form in the remaining variables. We first construct polynomial
families that contain the points whose $u$-coordinate is a suitable
prime. We then move any primitive point to
such a point by a bounded
sequence of polynomially parametrized transformations, and invert
that sequence. The primes are used only to prove that every target
is attained; they are not restrictions on the parameters of the
resulting maps. Section~\ref{sec:example} follows one point through
the construction. Section~\ref{sec:low} handles the smaller numbers
of variables and a useful special case in higher dimensions.
Finally, Section~\ref{sec:decision} proves the classification and
algorithm, while the appendices supply the effective group and
representative calculations needed to output the maps. Table~\ref{tab:cases} records the resulting parameter bounds.

\paragraph{Statement of AI use.}
The proofs were developed through an extended collaboration between the authors and ChatGPT. After partial results obtained by the authors and earlier models, the final step in the proof of Theorem~\ref{thm:main} was obtained with ChatGPT~6~Astra. The main text was drafted with ChatGPT~6~Astra under the authors' guidance; the introduction was written mainly by the authors and received language polishing from AI. Referee-style reports generated by Claude informed the final revisions. 

\section{Quadratic-form conventions}\label{sec:conventions}

Vectors are columns. We use the polar form $B_Q$ of the introduction
and its Gram matrix $G_Q=(B_Q(e_i,e_j))$, so
$Q(x)=\tfrac12x^{\mathsf T}G_Qx$. An integral quadratic form has an
integral polar matrix with even diagonal. Unless specified otherwise,
rank and isotropy are over $\Q$; for a nondegenerate form, the rank
equals the number of variables. Write $\operatorname{Rad}(Q)=\ker G_Q$,
$\langle a_1,\ldots,a_s\rangle=\sum a_ix_i^2$, and $Q_1\perp Q_2$
for an orthogonal sum. The hyperbolic plane is $H(u,v)=uv$; the
\emph{Witt index} is the number of hyperbolic planes in a maximal
orthogonal decomposition. A form is \emph{split} if it is a sum of
hyperbolic planes. For a commutative ring $R$, write $\GL_n(R)$ for
the invertible $n\times n$ matrices over $R$, and $\SL_n(R)$ for
those of determinant one. For a field $k_0$ of characteristic
different from two, write
\[
\SO(Q)(k_0)=\{g\in\SL_n(k_0):Q(gx)=Q(x)\text{ for all }x\in k_0^n\}.
\]
For nondegenerate $Q$, an isometry with integer matrix automatically
has integer inverse. A polynomial family of isometries is a matrix of
polynomials whose every parameter value is an isometry.

In a rational quadratic space $(V,Q)$, a full lattice $L\subset V$
is the $\Z$-span of a $\Q$-basis of $V$.
Polynomial maps into $L$ are written in a fixed $\Z$-basis.
The \emph{content} of a nonzero $x\in L$ is the largest integer $c>0$
with $x\in cL$; equivalently it is the gcd of the coordinates of $x$.
Thus $x$ is primitive exactly when its content is one. We also use level
sets $\{x\in L:Q(x)=m\}$ for rational $m$ and arbitrary full lattices.

\begin{lemma}[Hyperbolic splitting; {\cite[Chapter~IV, \S1.3, Proposition~3]{Serre}}]\label{lem:hyperbolic-splitting}
Over a field of characteristic different from two, a nondegenerate
isotropic quadratic form is isometric to $uv+q(z)$ with $q$
nondegenerate. The change of basis is computable from an isotropic
vector by linear algebra.
\end{lemma}
\begin{proof}
Choose $e\ne0$ with $Q(e)=0$ and $v$ with $B_Q(e,v)=1$.
Then $f=v-Q(v)e$ satisfies $Q(f)=0$ and $B_Q(e,f)=1$.
The span of $e,f$ is a hyperbolic plane; adjoining a basis of its
orthogonal complement gives the required coordinates.
\end{proof}

\section{Polynomial families and fixed denominators}\label{sec:denominators}
Frisch \cite[main theorem and Lemmas~2--3]{Frisch} proved that the
integer points in the image of a rational-coefficient polynomial map
on integer parameters form a finite union of polynomial families.
The same residue substitution also imposes fixed congruences.

\begin{lemma}[Residue substitutions]\label{lem:filter}
Let $\Phi\in D^{-1}\Z[\mathbf t]^n$, where $\mathbf t=(t_1,\ldots,t_N)$ and $D\geq1$ is fixed. Fix $M\ge1$ and $b\in\Z^n$, and let $\mathcal R\subseteq(\Z/DM\Z)^N$ be the set of residue vectors $a$ with $\Phi(a)\in b+M\Z^n$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item the condition $\Phi(\mathbf t)\in b+M\Z^n$ depends only on $\mathbf t\bmod DM$;
\item for each $a\in\mathcal R$, represented by an integer vector, the polynomial map $\mathbf s\mapsto\Phi(a+DM\mathbf s)$ has its constant term in $b+M\Z^n$ and all its nonconstant coefficients in $M\Z^n$; in particular it has integer coefficients;
\item the finitely many maps in \textup{(ii)} have union of images exactly $\Phi(\Z^N)\cap(b+M\Z^n)$, each uses the same $N$ parameters, and each satisfies every polynomial identity satisfied by $\Phi$.
\end{enumerate}
There are at most $(DM)^N$ maps. Taking $M=1$ retains precisely
the integer points in the image of $\Phi$. Several fixed congruences
can be imposed by using a common modulus and retaining all allowed
residue classes.
\end{lemma}
\begin{proof}
Put $f=D\Phi\in\Z[\mathbf t]^n$. The condition is
$f(\mathbf t)\equiv Db\pmod{DM}$.
For an allowed residue vector $a$, expanding each term shows that
every nonconstant coefficient of $f(a+DM\mathbf s)$ is divisible by
$DM$. Its constant coefficient is $f(a)\equiv Db\pmod{DM}$.
Dividing by $D$ proves the coefficient assertions. These substitutions
partition the allowed integer parameters and preserve all polynomial
identities.
\end{proof}

\begin{lemma}[Change of lattice]\label{lem:lattice}
Let $L_0,L$ be full lattices in a rational quadratic space $(V,Q)$,
with $Q(L_0)\subseteq\Z$. If every integral level on $L_0$ is a
finite union of polynomial families, the same is true of every rational
level on $L$.
Uniform bounds on parameters per family are preserved.
\end{lemma}
\begin{proof}
Choose $D,D'\ge1$ with $DL\subseteq L_0$ and $D'L_0\subseteq L$.
If $D^2m\notin\Z$, the level on $L$ is empty. Otherwise choose
finitely many polynomial maps $\Phi_j$ whose images exhaust the level
$D^2m$ on $L_0$, and divide their values by $D$.
In a basis of $L$, these maps have coefficient denominators dividing
$DD'$. Lemma~\ref{lem:filter} retains precisely their integral
values. Since $Q(\Phi_j/D)=D^{-2}Q(\Phi_j)=m$, the resulting
families exhaust the required level, without additional parameters.
\end{proof}

In particular, if $C\in\GL_n(\Q)$ and $Q(C\,\cdot)$ is integral,
take $L_0=C\Z^n$ and $L=\Z^n$ to transfer the polynomial families
for its integral levels to $Q$ on $\Z^n$.
Scalar multiples cause no further difficulty: for $c\in\Q^\times$,
$Q(x)=m$ is equivalent to $cQ(x)=cm$. Thus both the form and its
level are scaled together whenever we pass to a similar form.

\begin{lemma}[Content reduction]\label{lem:content-reduction}
Let $Q$ be integral on a lattice $L$. Suppose that on every integral
level, finitely many polynomial families contained in that level
together contain all primitive vectors. Then every integral level
is a finite union of polynomial families. Nonzero levels require no
additional parameters; the zero level requires at most one.
\end{lemma}
\begin{proof}
Every nonzero $x\in L$ is $cv$ for a primitive $v$ and an integer
$c>0$. If $Q(x)=m\ne0$, then $c^2\mid m$: use the finitely many
primitive levels $m/c^2$ and multiply their outputs by $c$
\cite[remark after Corollary~4, p.~982]{Vas}.
At zero, multiply the primitive-level families by a free integer
scalar; if there are none, use the constant zero map.
\end{proof}

Vaserstein's theorem \cite[Theorem~1]{Vas} gives a matrix with polynomial
entries and determinant identically one,
\begin{equation}\label{eq:Vasmap}
\mathcal V\in\SL_2(\Z[t_1,\ldots,t_{46}]),\qquad
\mathcal V(\Z^{46})=\SL_2(\Z).
\end{equation}
An explicit construction is given in \cite[Section~1, Proposition~1.5]{Vas}.

\section{Elementary isometries and a ternary representation}\label{sec:operations}
The high-rank argument concerns
\[
F(u,v,z)=uv+q(z),\qquad z\in\Q^r,\quad r\ge3,
\]
where $q$ is nondegenerate and integral. Theorem~\ref{thm:primecover}
constructs polynomial families containing points whose first coordinate
is a prime of the prescribed type. Theorem~\ref{thm:reduction} moves every
primitive point into that subset after a bounded integral rescaling.
Inverting this reduction and applying Lemma~\ref{lem:filter} gives
the required families; see \eqref{eq:finalmaps}.

Put
\[
q(z)=\tfrac12z^{\mathsf T}Gz,\qquad B(z,t)=z^{\mathsf T}Gt,
\qquad \Delta=|\det G|.
\]
Thus $G$ is integral with even diagonal and $\Delta>0$.
The elementary constructions in this section also apply in any
positive rank over a field of characteristic different from two.
For a vector $t$, define the Eichler transformations
\begin{align}
T_t(u,v,z)&=(u-B(z,t)-vq(t),\ v,\ z+vt),\label{eq:T}\\
S_t(u,v,z)&=(u,\ v-B(z,t)-uq(t),\ z+ut).\label{eq:S}
\end{align}
They preserve $F$, satisfy $T_sT_t=T_{s+t}$ and $S_sS_t=S_{s+t}$,
and have inverses $T_{-t},S_{-t}$
(see \cite[\S3]{Eichler} and \cite[\S3.1, (5)]{GHS}).
For integral $t$ they preserve the lattice and primitivity. We also use
$R_\epsilon(u,v,z)=(\epsilon u,\epsilon v,z)$, where $\epsilon=\pm1$.

Fix $w$ with $k=q(w)\ne0$. The classical action
$X\mapsto gXg^{\mathsf T}$ of $\SL_2$ on symmetric binary matrices,
applied to
\[
X=\begin{pmatrix}u&B(z,w)/2\\B(z,w)/2&-kv\end{pmatrix},
\]
and fixing the component of $z$ orthogonal to $w$, defines a
transformation $\rho_w(g)$. For
$g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$,
its coordinates are
\begin{align}
u'&=a^2u+abB(z,w)-kb^2v,\label{eq:rho-u}\\
v'&=d^2v-\frac{c^2u+cdB(z,w)}k,\\
z'&=z+\left(\frac{acu+bcB(z,w)}k-bdv\right)w.\label{eq:rho-z}
\end{align}

\begin{lemma}\label{lem:rho}
Over any field $E$ of characteristic different from two,
$\rho_w$ is a representation of $\SL_2(E)$ by isometries of $F$,
fixing $\{(0,0,z):B(z,w)=0\}$ pointwise.
For integral $q,w$, both $\rho_w(g)$ and $\rho_w(g)^{-1}$ have
matrix entries in $k^{-1}\Z[a,b,c,d]$.
\end{lemma}
\begin{proof}
Write $z=\lambda w+z_\perp$, with $\lambda=B(z,w)/(2k)$.
Then $\det X=-k(uv+k\lambda^2)$, while $q(z_\perp)$ is fixed.
This proves preservation of $F$ and the representation identity.
The off-diagonal entry transforms to
$acu+(ad+bc)k\lambda-bdkv$; using $ad-bc=1$ gives
\eqref{eq:rho-z}. The displayed formulas prove the denominator
bound, also for the inverse after replacing $(a,b,c,d)$ by
$(d,-b,-c,a)$.
\end{proof}

Substituting Vaserstein's matrix \eqref{eq:Vasmap} gives polynomial
isometry families in $46$ unrestricted integer parameters, with
denominators dividing $k$.

\begin{lemma}[Moving the first coordinate]\label{lem:move-first}
Let $q$ be nondegenerate in $r\ge1$ variables over a finite field
$\mathbb F$ of odd order. For every nonzero
$(u,v,z)\in\mathbb F^{r+2}$, some $t\in\mathbb F^r$ makes the
first coordinate of $T_t(u,v,z)$ nonzero.
\end{lemma}
\begin{proof}
The polynomial $u-B(z,t)-vq(t)$ is nonzero by nondegeneracy.
Its degree in each variable is at most $2<|\mathbb F|$, so it
cannot vanish on all of $\mathbb F^r$, by the usual root bound
applied successively to the variables.
\end{proof}

\section{An imaginary quadratic field of prime discriminant}\label{sec:field}
For a number field $K$, write $\OO_K$ for its ring of integers.
A prime ideal $\mathfrak p$ above $p$ has \emph{residue degree one}
when $\OO_K/\mathfrak p\simeq\F_p$.
For quadratic $K$, a bar denotes conjugation, and
$\Tr(\alpha)=\alpha+\bar\alpha$, $\Nm(\alpha)=\alpha\bar\alpha$.
A rational prime $p$ \emph{splits} in $K$ when
$p\OO_K=\mathfrak p\bar{\mathfrak p}$ with two distinct prime ideals;
both then have residue degree one.
Write $\Q_\ell$ for the $\ell$-adic field. For rational $a\ne0$,
$v_\ell(a)$ is the exponent of $\ell$ in $a$, with $v_\ell(0)=\infty$.

\begin{lemma}\label{lem:field}
Let $q$ be a nondegenerate rational quadratic form of rank $r\ge3$.
Outside any prescribed finite set of rational primes there is a
prime $P\equiv3\pmod8$ such that $q$ is isotropic over
$K=\Q(\sqrt{-P})$, whose discriminant is $-P$.
For $r\ge5$, every imaginary quadratic field makes $q$ isotropic.
\end{lemma}
\begin{proof}
If $r\ge5$, $q$ is isotropic over every $\Q_\ell$
\cite[Chapter~IV, Theorem~6]{Serre}, hence over every finite
completion of $K$. Its complex completions present no obstruction,
so Hasse--Minkowski proves the last assertion
\cite[Theorem~14.6.9]{Voight}.

For $r=3,4$, choose a nondegenerate ternary subform
$aX^2+bY^2+cZ^2$. It is isotropic precisely when the quaternion
algebra $\mathscr A=(-ab,-ac)_\Q$ splits, that is, becomes $M_2(\Q)$
\cite[\S5.3.23 and Main Theorem~5.4.4]{Voight}.
Here $(s,t)_\Q$ is generated by $\iota,\jmath$ with
$\iota^2=s$, $\jmath^2=t$ and $\iota\jmath=-\jmath\iota$.
Let $\Sigma$ be the finite set of rational primes where
$\mathscr A$ ramifies, meaning that it is not a matrix algebra over
$\Q_\ell$. For each odd $\ell\in\Sigma$, prescribe
a nonzero class of $P\bmod\ell$ for which $-P$ is a nonsquare,
and impose $P\equiv3\pmod8$. The Chinese remainder theorem and
Dirichlet's theorem provide infinitely many such primes $P$
\cite[Chapter~VI, \S4.1]{Serre}.
No ramified place of $\mathscr A$ splits in $K$: at $2$ this uses
$-P\equiv5\pmod8$, and a real place becomes complex.
Consequently $K$ splits $\mathscr A$
\cite[Proposition~14.6.7]{Voight}, proving isotropy.
In both cases choose $P$ outside the prescribed set.
Since $P\equiv3\pmod4$, $\operatorname{disc}(K)=-P$.
\end{proof}

The congruence modulo $8$ handles possible ramification of
$\mathscr A$ at $2$; the descent itself requires only
$P\equiv3\pmod4$.

\section{Polynomial maps for quadratic levels over finite fields}\label{sec:modular}
Put
\[
\mathcal U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\qquad
\mathcal L(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\qquad
\mathcal W_2(x,y)=\mathcal U(x)\mathcal L(y)
 =\begin{pmatrix}1+xy&x\\y&1\end{pmatrix}.
\]

\begin{lemma}[Two elementary factors]\label{lem:rowword}
Let $\mathbb F$ be a finite field of odd order and
$d,U\in\mathbb F^\times$. Some first row $(a,b)$ of
$\mathcal W_2(x,y)$ satisfies $a^2-db^2=U$.
\end{lemma}
\begin{proof}
For $U=1$, take $x=y=0$. Otherwise the binary quadratic count
\cite[Lemma~6.24]{LidlNiederreiter} gives
\[
\#\{(a,b):a^2-db^2=U\}=|\mathbb F|-\chi(d),
\]
where $\chi(0)=0$ and $\chi(x)$ is $1$ or $-1$ according as
$x\ne0$ is a square or a nonsquare.
At most two solutions have $b=0$, so one has $b\ne0$ when
$|\mathbb F|\ge5$. For $|\mathbb F|=3$, $U\ne1$ is a nonsquare
and every solution has $b\ne0$. Set $x=b$, $y=(a-1)/b$.
\end{proof}

\begin{samepage}
\begin{lemma}[Reduction onto finite-field levels]\label{lem:modular}
Let $q$ be a nondegenerate rational quadratic form in $r\ge3$
variables, isotropic over a number field $K$. For every $m\in\Z$
there is a polynomial map $Z_m\in K[\boldsymbol\theta]^r$ with
$q(Z_m)=m$, using $N=2r-2$ parameters if $m\ne0$ and $N=2r-3$
if $m=0$. There are an integer $D_Z>0$ and a finite set
$\mathcal B_0$ of rational primes, both independent of $m$, with the
following properties. Put $\mathcal B=\mathcal B_0\cup\{p:p\mid m\}$
for $m\ne0$ and $\mathcal B=\mathcal B_0$ for $m=0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $D_ZZ_m\in\OO_K[\boldsymbol\theta]^r$;
\item if $\mathfrak p$ has residue degree one above $p\notin\mathcal B$,
the reductions of $Z_m(\Z^N)$ exhaust $q=m$ over $\OO_K/\mathfrak p$.
\end{enumerate}
The set $\mathcal B_0$ includes $2$ and the primes dividing $D_Z$
or the coefficient denominators of $q$.
Only imaginary quadratic $K$ will be used below.
\end{lemma}
\end{samepage}
\begin{proof}
By Lemma~\ref{lem:hyperbolic-splitting}, fix $C\in\GL_r(K)$ with
\[
q(C(U,V,W))=UV+q_1(W),\qquad \operatorname{rank}q_1=r-2\ge1.
\]
Choose $w_0$ with $k_0=q_1(w_0)\ne0$.
In this proof $T,S,\rho_{w_0}$ refer to this auxiliary form,
using \eqref{eq:T}--\eqref{eq:rho-z} with $q_1$ in place of $q$.
Define
\begin{align}
Z_m&=C\,T_{\mathbf t_T}S_{\mathbf t_S}
 \rho_{w_0}(\mathcal W_2(a_1,a_2))(1,m,0),\quad m\ne0,
 \label{eq:aux-nonzero}\\
Z_0&=C\,T_{\mathbf t_T}S_{\mathbf t_S}(a_0,0,0),
 \label{eq:aux-zero}
\end{align}
where $\mathbf t_T,\mathbf t_S\in\Z^{r-2}$ and all scalar
parameters are integers. The initial vectors have value $m$ under
$UV+q_1(W)$, which $T,S$ and $\rho_{w_0}$ preserve; hence
$q(Z_m)=m$ identically.
The first is polynomial jointly in its parameters and $m$, so
one integer $D_Z$ clears denominators in both formulas for every $m$.

Choose $\mathcal B_0$ so that outside it the coefficients of
$C,C^{-1},q,q_1,w_0,k_0^{-1}$ and the inverse polar determinant
of $q_1$ are integral. Include $2$ and the prime divisors of $D_Z$.
Then reduction preserves the splitting, the nondegeneracy of $q_1$,
and $k_0\ne0$.

At a prime in (ii), work over $\OO_K/\mathfrak p\simeq\F_p$.
Apply Lemma~\ref{lem:move-first} to $UV+q_1(W)$, whose residual
form $q_1$ has rank $r-2\ge1$, to move a nonzero target to one
with first coordinate $U\ne0$. If $m\ne0$, every target is
nonzero because $p\nmid m$, and
Lemma~\ref{lem:rowword} gives a first row $(a,b)$ with
$a^2-k_0mb^2=U$. Thus $\rho_{w_0}(\mathcal W_2)(1,m,0)$ has
first coordinate $U$. The factor $S_{\mathbf t_S}$ gives it any
required $W$-coordinates, and the level equation forces $V$.
The factor $T_{\mathbf t_T}$ reverses the initial move.
For $m=0$, start instead from $(U,0,0)$; $a_0=0$ also attains zero.
Residue degree one ensures that all these parameter residues lift
to ordinary integers, proving (ii).
\end{proof}

\begin{remark}
The condition $r\ge3$ is essential here. For a split binary form,
$U(\boldsymbol\theta)V(\boldsymbol\theta)=m\ne0$ forces both
polynomials to be constant. Finitely many such maps cannot exhaust
the levels $UV=m$ over residue fields of unbounded size.
\end{remark}

\section{The trace equation and quadratic descent}\label{sec:descent}
Fix a prime $P\equiv3\pmod4$ and put
\[
K=\Q(\sqrt{-P}),\qquad
\omega=(1+\sqrt{-P})/2,\qquad \OO_K=\Z[\omega].
\]
Conjugation of polynomials acts on coefficients and fixes parameters.
The descent uses a trace-one element $\alpha=A\pi$ to combine
$Z$ and $\bar Z$. Choosing $\pi$ in a prime ideal ensures the
desired residue; its norm need only be a bounded multiple of $p$.

\begin{lemma}[The trace equation]\label{lem:trace}
The coordinate vectors of pairs $\pi,A\in\OO_K$ satisfying
\begin{equation}\label{eq:trace}
\Tr(A\pi)=1
\end{equation}
are covered by at most $P^{46}$ integer-coefficient polynomial
maps with $46$ parameters each, satisfying the equation identically.
For $\pi=a_1+a_2\omega$, such an $A$ exists precisely when
$\gcd(a_1,a_2)=1$ and $P\nmid\Nm(\pi)$.
\end{lemma}
\begin{proof}
Write $A=c_1+c_2\omega$ and set
$X=2a_1+a_2$, $Y=a_1+(1-P)a_2/2$.
Then \eqref{eq:trace} is $c_1X+c_2Y=1$, so it corresponds to
\[
\begin{pmatrix}X&Y\\-c_2&c_1\end{pmatrix}\in\SL_2(\Z),
\qquad X\equiv2Y\pmod P,
\]
with inverse coordinates
\[
a_1=\frac{(P-1)X/2+Y}{P},\qquad a_2=\frac{X-2Y}{P}.
\]
Substitute \eqref{eq:Vasmap} and apply Lemma~\ref{lem:filter}
with denominator $P$ and modulus one.
For the criterion, $A$ exists exactly when $\gcd(X,Y)=1$.
Away from $P$, the inverse formulas identify common prime divisors
of $X,Y$ with those of $a_1,a_2$. At $P$, use
$2Y=X-Pa_2$ and $4\Nm(\pi)=X^2+Pa_2^2$.
\end{proof}

\begin{lemma}[Descent identity]\label{lem:identity}
Let $q$ be rational, with polar form $B$, and let polynomial vectors
$Z$ over $K$ and polynomials $A,\pi$ over $\OO_K$, in independent
parameter blocks, satisfy $q(Z)=m\in\Q$ and $\Tr(A\pi)=1$.
Writing $\alpha=A\pi$, the rational polynomial coordinates
\begin{align}
u&=\Nm(\pi),\label{eq:descent-u}\\
v&=\Nm(A)\bigl(2m-B(Z,\bar Z)\bigr),\\
z'&=\bar\alpha Z+\alpha\bar Z\label{eq:descent-z}
\end{align}
satisfy $uv+q(z')=m$ identically.
\end{lemma}
\begin{proof}
Conjugation fixes these coordinates. Since $q(Z)=q(\bar Z)=m$,
\[
q((1-\lambda)Z+\lambda\bar Z)
=m+\lambda(1-\lambda)\bigl(B(Z,\bar Z)-2m\bigr).
\]
Take $\lambda=\alpha$, using $1-\alpha=\bar\alpha$ and
$\alpha\bar\alpha=\Nm(A)\Nm(\pi)$.
\end{proof}

\begin{lemma}[Bounded norm multiples]\label{lem:bounded-norm}
If $p\ne P$ splits in $K$, then either prime $\mathfrak p$ above
$p$ contains $\pi=a_1+a_2\omega$ with
\[
\gcd(a_1,a_2)=1,\qquad \Nm(\pi)=cp,\qquad 1\le c<P.
\]
For this $\pi$ there is $A\in\OO_K$ with $\Tr(A\pi)=1$.
\end{lemma}
\begin{proof}
Put $H_p=\lfloor\sqrt p\rfloor$. Among the $(H_p+1)^2>p$ elements
$a+b\omega$, $0\le a,b\le H_p$, two agree modulo $\mathfrak p$.
Their difference is a nonzero $\pi_0=a+b\omega\in\mathfrak p$
with $|a|,|b|\le H_p$. Divide by $g=\gcd(a,b)$; since $g<p$,
the resulting primitive $\pi$ still belongs to $\mathfrak p$.
Its positive norm is divisible by $p$, and
\[
0<\Nm(\pi)\le a^2+ab+\frac{P+1}{4}b^2
\le\frac{P+9}{4}H_p^2\le PH_p^2<Pp.
\]
Thus $\Nm(\pi)=cp$ with $1\le c<P$, so $P\nmid\Nm(\pi)$.
Apply Lemma~\ref{lem:trace}. This is the pigeonhole argument
underlying Thue's lemma \cite[Theorem~2.33]{Shoup}.
\end{proof}

\begin{theorem}[Points with prime first coordinate]\label{thm:primecover}
Let $q\in\Z[z_1,\ldots,z_r]$ be nondegenerate, $r\ge3$, and
isotropic over $K=\Q(\sqrt{-P})$, where $P\equiv3\pmod4$ is prime.
For each $m\in\Z$, finitely many integer-coefficient polynomial
families on $X_m(uv+q)$ contain every point $(p,v,z)$ for which
$p$ splits in $K$ and avoids a fixed finite exceptional set
$\mathcal B_m$. Each family uses $3r+44$ parameters for $m\ne0$
and $3r+43$ for $m=0$.
\end{theorem}
\begin{proof}
Take $Z_m,D_Z,\mathcal B$ from Lemma~\ref{lem:modular}, and set
$\mathcal B_m=\mathcal B$. Combining $Z_m$ with each map of
Lemma~\ref{lem:trace} in the descent identity
(Lemma~\ref{lem:identity}) gives rational
polynomial maps $(u,v,z')$ on $F=m$. Their coordinates
$u,D_Zz',D_Z^2v$ have integer coefficients: they are algebraic
integers fixed by conjugation.

For each $1\le c<P$, compose with $S_{\mathbf s/(D_Zc)}$,
$\mathbf s\in\Z^r$, and the fixed rational isometry
\[
\mathcal N_c(u,v,z)=(u/c,cv,z).
\]
The resulting map is
\[
\left(\frac uc,\quad
cv-\frac{B(z',\mathbf s)}{D_Z}
-\frac{u q(\mathbf s)}{D_Z^2c},\quad
z'+\frac{u\mathbf s}{D_Zc}\right),
\]
with coefficient denominator dividing $D_Z^2c$.

For a target $(p,v_0,z_0)$, the split prime $p$ differs from the
ramified prime $P$. Choose $\mathfrak p$ above $p$ and use
Lemma~\ref{lem:bounded-norm} to obtain $\pi,A$ with
$\Nm(\pi)=cp$, $\Tr(A\pi)=1$. Realize them by trace parameters.
Since $q(z_0)\equiv m\pmod{\mathfrak p}$, choose parameters with
$Z_m\equiv z_0\pmod{\mathfrak p}$. Both $Z_m$ and $\bar Z_m$ are
integral at $\mathfrak p$, since
$p\nmid D_Z$. Thus $\alpha\equiv0$, $\bar\alpha\equiv1$
imply $z'\equiv z_0\pmod{\mathfrak p}$.
As $p\nmid D_Z$ and $D_Zz'$ is integral,
\[
D_Z(z'-z_0)\in\mathfrak p\OO_K^r\cap\Z^r=p\Z^r.
\]
The integral choice $\mathbf s=D_Z(z_0-z')/p$ therefore corrects
the $z$-coordinates. The level equation forces the corrected point
to be $(cp,v_0/c,z_0)$, and $\mathcal N_c$ gives the target.
Lemma~\ref{lem:filter} retains exactly the integral values, without
losing any target or adding parameters. The count is
$N+46+r$, giving the stated bounds.
\end{proof}

\section{Compatible prime representation}\label{sec:prime-representation}
The content of an integral binary form is the gcd of its
coefficients; the form is primitive when this is one.
We use Weber's theorem that every primitive positive definite
integral binary quadratic form represents infinitely many primes
(see \cite{Weber} and \cite[Theorem~9.12]{Cox}).

\begin{lemma}\label{lem:simultaneous}
Let $P\equiv3\pmod4$ be prime. Every primitive positive definite
integral binary form $f$ of discriminant $\mathfrak D$ with
$P\nmid\mathfrak D$ represents infinitely many primes splitting
in $\Q(\sqrt{-P})$, avoiding any prescribed finite set.
\end{lemma}
\begin{proof}
The reduction of $f$ modulo $P$ is nondegenerate and represents $1$
\cite[Chapter~IV, \S1.7, Proposition~4]{Serre}.
Rescaling a representing vector gives either $(t,1)$ or $(1,0)$
on which $f$ takes a nonzero square value. Lifting $t$ to an
integer gives a primitive $v\in\Z^2$; complete it to the first column of
$U_0\in\SL_2(\Z)$. Write
\[
f\!\left(U_0\binom XY\right)=a_fX^2+b_fXY+c_fY^2.
\]
Then $P\nmid a_f$ and $a_f$ is a square modulo $P$. The form
\[
g(X,Y)=a_fX^2+Pb_fXY+P^2c_fY^2
\]
is positive definite and primitive: a common prime divisor other
than $P$ would divide $a_f,b_f,c_f$, and $P\nmid a_f$.
By Weber's theorem it represents infinitely many primes $p$.
For $p\ne2,P$, its representation gives
$p\equiv a_fX^2\not\equiv0\pmod P$. Quadratic reciprocity yields
$\left(\frac{-P}{p}\right)=\left(\frac pP\right)=1$,
so $p$ splits in $\Q(\sqrt{-P})$
\cite[(1.12) and Proposition~5.16]{Cox}.
It is also represented by $f$; discard the prescribed finite set.
\end{proof}

\section{Prime-coordinate reduction with the required splitting}\label{sec:reduction}
Assume that $q$ has positive index of inertia at least two.
Rational diagonalization and clearing denominators give fixed
$w,h\in\Z^r$ with
\[
k=q(w)>0,\qquad q(h)>0,\qquad B(w,h)=0.
\]
Choose $P$ by Lemma~\ref{lem:field}, avoiding the prime divisors
of $2kq(h)\Delta$, and put $K=\Q(\sqrt{-P})$.

\begin{lemma}[Bounded content]\label{lem:content}
For every primitive $(u,v,z)$ with $u\ne0$, some $t\in\Z^r$
makes $S_t(u,v,z)=(u,v',z')$ satisfy
\[
\gcd(u,v')=\gcd(u,v,(Gz)_1,\ldots,(Gz)_r)\mid\Delta.
\]
\end{lemma}
\begin{proof}
For each $\ell\mid u$, let
$e=\min\{v_\ell(u),v_\ell(v),v_\ell((Gz)_1),\ldots,v_\ell((Gz)_r)\}$.
If $e<v_\ell(u)$, the affine polynomial
$(v-(Gz)\cdot t)/\ell^e$ is nonzero modulo $\ell$; choose
$t\bmod\ell$ where it is nonzero. Since $uq(t)$ vanishes modulo
$\ell^{e+1}$, this gives the desired valuation of $v'$.
The Chinese remainder theorem gives all choices simultaneously.

Let $g$ denote the displayed gcd before transformation.
The identity $\operatorname{adj}(G)Gz=(\det G)z$ shows that
$g$ divides $(\det G)z_i$ for every $i$, as well as $u,v$.
Primitivity then gives $g\mid\det G$.
\end{proof}

\begin{proposition}\label{prop:binary}
Every primitive integral point $x$ can be moved to
$x'=S_{\mathbf s}R_\epsilon T_{\mathbf t}x=(u,v,z)$, with
$\mathbf s,\mathbf t\in\Z^r$, $\epsilon=\pm1$, such that
$u>0$, $P\nmid u$, and
\[
\beta_{x'}(\xi,\eta)=u\xi^2+B(z,w)\xi\eta-kv\eta^2
\]
is positive definite, has content $\kappa\mid k\Delta$, and
has discriminant prime to $P$.
\end{proposition}
\begin{proof}
Primitivity and $P\nmid\Delta$ allow
Lemma~\ref{lem:move-first} modulo $P$; choose $T_{\mathbf t}$
with $P\nmid u$, and $R_\epsilon$ with $u>0$.
Lemma~\ref{lem:content} then makes $\gcd(u,v)\mid\Delta$.
Apply $S_{u\tau h}$, obtaining
\[
z_\tau=z+u^2\tau h,\qquad
v_\tau=v-u\tau B(z,h)-u^3\tau^2q(h).
\]
Since $v_\tau-v$ is a multiple of $u$, this preserves
$\gcd(u,v)$; it also preserves $u$ and $B(z,w)$. The new discriminant is
\[
\mathscr D(\tau)=B(z,w)^2+4kuv
-4ku^2\tau B(z,h)-4ku^4\tau^2q(h).
\]
Its leading coefficient is negative and nonzero modulo $P$.
Since $P\ge3$, some residue class avoids its at most two roots;
choose $\tau$ there with sufficiently large absolute value.
Then $\mathscr D(\tau)<0$ and $P\nmid\mathscr D(\tau)$.
Moreover,
$\kappa=\gcd(u,B(z_\tau,w),kv_\tau)
\mid k\gcd(u,v_\tau)\mid k\Delta$.
The two $S$-transformations combine into one.
\end{proof}

\begin{theorem}[Compatible prime-coordinate reduction]\label{thm:reduction}
There are two rational polynomial isometry families
$\mathcal A_\epsilon(\boldsymbol\xi)$ of $F$, $\epsilon=\pm1$,
each with $46+2r$ parameters, such that
$k\mathcal A_\epsilon$ and $k\mathcal A_\epsilon^{-1}$ have
integer-coefficient entries. For every primitive integral $x$ and
finite set of primes $\mathcal E$, some integer parameter choice gives
\[
y=k\mathcal A_\epsilon(\boldsymbol\xi)x\in\Z^{r+2},\qquad
y_1=\delta_0p,\qquad F(y)=k^2F(x),
\]
where $\delta_0>0$ divides $k^2\Delta$ and $p\notin\mathcal E$
splits in $K$. The families depend only on the fixed data above.
\end{theorem}
\begin{proof}
Apply Proposition~\ref{prop:binary}. Dividing $\beta_{x'}$ by
$\kappa$ divides its discriminant by $\kappa^2$, so the resulting
primitive form still has discriminant prime to $P$.
Lemma~\ref{lem:simultaneous} gives $\beta_{x'}(a,b)=\kappa p$
for a prime of the required type. The pair $(a,b)$ is primitive
because its square content divides $p$. Complete it to the first
row of $g\in\SL_2(\Z)$. By \eqref{eq:rho-u}, the first coordinate
of $\rho_w(g)x'$ is exactly this binary-form value. Multiplying
by $k$ clears denominators and gives $\delta_0=k\kappa\mid k^2\Delta$.
Thus take
\[
\mathcal A_\epsilon
=\rho_w(\mathcal V(\mathbf a))S_{\mathbf s}R_\epsilon T_{\mathbf t}.
\]
Lemma~\ref{lem:rho} bounds the denominators of this product and
its inverse; its parameter count is $46+2r$.
\end{proof}

\section{Completion of the proof in rank at least five}\label{sec:complete}
\begin{theorem}\label{thm:high}
Let $q$ be a nondegenerate integral quadratic form in $r\ge3$
variables. Every integral level of $uv+q(z)$ is a finite union
of integer-coefficient polynomial families.
\end{theorem}
\begin{proof}
Since $r\ge3$, $q$ or $-q$ has positive index at least two.
Replacing $(q,m,u)$ by $(-q,-m,-u)$ if necessary, assume this
for $q$. Choose $w,h,k$ first, then $P,K$ as in
Section~\ref{sec:reduction}. At level $k^2m$, construct the maps
$\Psi_i$ and exceptional set $\mathcal B_{k^2m}$ of
Theorem~\ref{thm:primecover}. All these choices precede the target.

For a primitive $x\in X_m(F)$,
Theorem~\ref{thm:reduction} with $\mathcal E=\mathcal B_{k^2m}$ gives
\[
x\xrightarrow{\ k\mathcal A_\epsilon(\boldsymbol\xi)\ }
(\delta_0p,v,z)
\xrightarrow{\ \mathcal N_{\delta_0}\ }
(p,\delta_0v,z)=\Psi_i(\boldsymbol\eta).
\]
Consequently the finitely many rational polynomial maps
\begin{equation}\label{eq:finalmaps}
\frac1k\mathcal A_\epsilon(\boldsymbol\xi)^{-1}
\mathcal N_{\delta_0}^{-1}\Psi_i(\boldsymbol\eta),
\qquad \epsilon=\pm1,\quad 0<\delta_0\mid k^2\Delta,
\end{equation}
lie on $F=m$ and cover every primitive integral point.
More explicitly, writing $\mathcal D(Z,\pi,A)$ for the map of
Lemma~\ref{lem:identity}, each $\Psi_i$ is a residue substitution into
\[
\mathcal N_cS_{\mathbf s/(D_Zc)}
\mathcal D\bigl(Z_{k^2m}(\boldsymbol\theta),
\pi_j(\mathbf a),A_j(\mathbf a)\bigr),
\]
where $(\pi_j,A_j)$ ranges over the trace maps of
Lemma~\ref{lem:trace} and $1\le c<P$.
Thus the finite choices are $\epsilon,\delta_0,c,j$ and the residue
classes. All these maps have coefficient denominators independent of $m$.
Apply Lemma~\ref{lem:filter} to \eqref{eq:finalmaps}, then the common
content reduction, Lemma~\ref{lem:content-reduction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} in rank $n\ge5$]
Lemma~\ref{lem:hyperbolic-splitting} over $\Q$, followed by
clearing denominators in the complementary basis, gives
$Q(C(u,v,z))=uv+q(z)$ with $C\in\GL_n(\Q)$ and $q$ integral,
nondegenerate, of rank $n-2$. Apply Theorem~\ref{thm:high} on
$C\Z^n$ and transfer to $\Z^n$ by Lemma~\ref{lem:lattice}.
\end{proof}

\begin{remark}[Parameters and number of families]\label{rem:parameters}
Here $n\ge5$ and $r=n-2$. Theorems~\ref{thm:primecover} and~\ref{thm:reduction}
give $(3r+44)+(46+2r)=5r+90=5n+80$ parameters per family
for $m\ne0$. At zero, the prime-coordinate construction saves one
parameter and content reduction adds one. Residue substitutions,
finite choices and lattice changes add none.

For fixed $Q$ and $m\ne0$, the number of families is at most
\[
C_Qs(|m|),\qquad
s(a)=\#\{d\in\Z_{>0}:d^2\mid a\},
\]
for a computable constant $C_Q$. Indeed, Lemma~\ref{lem:modular}
chooses $D_Z$ uniformly in $m$, and all subsequent denominators
and finite choices are fixed. Primes dividing $m$ affect only
prime avoidance. Thus the primitive construction uses a bounded
number of residue substitutions, while content adds $s(|m|)$.
A lattice change replaces $m$ by $D^2m$ and changes only the
constant, since $s(D^2a)\le s(D^2)s(a)$.
In particular the number is bounded uniformly for squarefree $m$.
For every $\varepsilon>0$ it is at most
$C_{Q,\varepsilon}|m|^\varepsilon$: indeed,
$s(a)\le\prod_{\ell\mid a}(v_\ell(a)+1)$, and
$e+1\le\ell^{\varepsilon e}$ for $e\ge1$ and all sufficiently large
primes $\ell$; the finitely many remaining primes contribute a bounded
factor. The constant can be enormous: even the trace step permits
$P^{46}$ maps, before subsequent residue substitutions.
\end{remark}

\section{A worked example}\label{sec:example}
Take $q(z)=z_1^2+z_2^2+z_3^2$, $m=-1$,
$K=\Q(\sqrt{-3})$, and $\omega=(1+\sqrt{-3})/2$.
Choose $w=e_1,h=e_2$, so $k=1$, $\Delta=8$ and
$P=3\nmid2kq(h)\Delta$. The identity
$q(1,\omega,\omega-1)=0$ gives the required isotropy.
For the primitive point
\[
x=(55,-2,-10,-3,0),\qquad
\beta_x(X,Y)=55X^2-20XY+2Y^2,
\]
the preparatory transformations can be identities.
The binary form is primitive, positive definite, of discriminant
$-40$, and represents $7$ at $(1,4)$. Thus
\[
\rho_{e_1}(\mathcal U(4))x=(7,-2,-2,-3,0).
\]

Put $Z=(\omega,\omega-1,0)$, $\zeta=(\omega-1,-\omega,0)$,
and take $C$ with columns $(Z+e_3)/2,(e_3-Z)/2,\zeta$.
Then $q(C(U,V,W))=UV-W^2$, $\det C=-1/2$ and
$C^{-1}\in M_3(\OO_K)$. With $w_0=1,k_0=-1$,
Lemma~\ref{lem:modular} gives $Z_{-1}(0)=Z$, $D_Z=2$ and
exceptional set $\{2\}$. Choose
\[
\pi=2+\omega,\quad A=\omega,\quad\alpha=-1+3\omega;
\qquad \Nm(\pi)=7,\quad\Nm(A)=1,\quad\Tr(\alpha)=1.
\]
Modulo $(\pi)$, $\omega\equiv-2$, so
$Z\equiv z_0=(-2,-3,0)$. Since $B(Z,\bar Z)=4$, descent gives
$(u,v,z')=(7,-6,5,4,0)$. The correcting parameter
$\mathbf s=D_Z(z_0-z')/7=(-2,-2,0)$ yields
\[
S_{\mathbf s/2}(7,-6,5,4,0)=(7,-2,-2,-3,0),
\]
and $\rho_{e_1}(\mathcal U(-4))$ returns this point to $x$.
Here zero parameters in $Z_{-1}$ already give the required residue;
in general its parameters must be chosen to match the target modulo
$\mathfrak p$.

A norm factor greater than one can be unavoidable. Take $P=59$,
$p=5$, and $\omega=(1+\sqrt{-59})/2$. The polynomial
$T^2-T+15$ splits modulo $5$, so $5$ splits in $K$.
There is no element of norm $5$, since
\[
\Nm(a+b\omega)=(a+b/2)^2+59b^2/4
\]
exceeds $5$ for $b\ne0$ and is a square for $b=0$.
Nevertheless $\pi=\omega\in(5,\omega)$ has norm $15=3p$,
and $A=1$ gives $\Tr(A\pi)=1$. The final rescaling
$\mathcal N_3$ sends $(15,v_0/3,z_0)$ to $(5,v_0,z_0)$.

\section{Orbit constructions}\label{sec:low}
The cases of rank at most four follow from known polynomial matrix
families and finiteness of integral orbits. We also record the resulting
Gaussian formulas and extend Vaserstein's two-plane construction to
rational splittings and arbitrary lattices.

Let $Q$ be a nondegenerate rational quadratic form on $V$, and let
$L\subset V$ be a full lattice. Let $O(Q)$ denote the group of all
isometries of $Q$, and write
\[
\Omega_L=\{g\in O(Q)(\Q):gL=L\},\qquad
\Gamma_L=\{g\in\SO(Q)(\Q):gL=L\}.
\]
Thus $[\Omega_L:\Gamma_L]\le2$; for $L=\Z^n$ we also write
$\Gamma_L=\SO(Q,\Z)$.

\paragraph{Polynomial matrix families.}
For $\SL_2(\Z)$ use the $46$-parameter map $\mathcal V$ in
\eqref{eq:Vasmap}. For imaginary quadratic $E$, Larsen--Nguyen
\cite[Theorem~1.9]{LN} give a polynomial parametrization of
$\SL_2(\OO_E)$; Appendix~\ref{sec:effective-groups} makes the
construction and parameter bounds explicit. For real quadratic $E$,
Morgan--Rapinchuk--Sury give nine elementary factors
\cite[Theorem~1.1]{MRS}; the corrected theorem of Jordan--Zaytman
\cite[Theorem~1.2]{JZ} gives at most eight elementary factors, starting
with a lower triangular factor. Combining consecutive factors of the
same type and padding with zero parameters gives the surjective map
\begin{equation}\label{eq:real-word}
\mathcal L(t_1)\mathcal U(t_2)\mathcal L(t_3)\mathcal U(t_4)
\mathcal L(t_5)\mathcal U(t_6)\mathcal L(t_7)\mathcal U(t_8),
\qquad t_j\in\OO_E.
\end{equation}
An integral basis converts its eight ring parameters into $16$ integer
parameters. Here $\mathcal U,\mathcal L$ are the elementary matrices
of Lemma~\ref{lem:rowword}.

\subsection{Finiteness and transfer of orbits}
\begin{lemma}[Orbit finiteness]\label{lem:orbits}
Let $Q$ be nondegenerate and $L$ a full lattice in its rational
quadratic space. Every nonzero rational level on $L$, and the set of
primitive isotropic vectors in $L$, consists of finitely many
$\Gamma_L$-orbits. The same holds for every subgroup of finite index
in $\Gamma_L$.
\end{lemma}
\begin{proof}
After scaling $Q$ and the prescribed level together, assume $Q$ is
integral on $L$. The effective
reduction in Lemma~\ref{lem:effective-grams} gives finitely many Gram
matrices for lattice bases beginning with a primitive vector of a
prescribed value. Equal Gram matrices give vectors in the same
$\Omega_L$-orbit. At a nonzero level $m$, only contents $c$ with
$c^2\mid m$ occur. Finally, passing from $\Omega_L$ to $\Gamma_L$,
or to a subgroup of finite index, splits each orbit into finitely many
orbits. For nonzero levels, existence also follows from
\cite[Theorem~6.9]{BHC}.
\end{proof}

An arithmetic subgroup is one commensurable with the integral points
in a faithful rational matrix representation; commensurability means
that the intersection has finite index in both groups. Surjectivity
of algebraic groups is understood over an algebraic closure of $\Q$,
and need not imply surjectivity on rational points.

\begin{lemma}[Arithmetic images]\label{lem:spinindex}
Let $\varphi:\mathcal G\to\SO(Q)$ be a surjective homomorphism of
algebraic groups over $\Q$. If $\Lambda\subset\mathcal G(\Q)$ is
arithmetic and $\varphi(\Lambda)\subseteq\Gamma_L$, then
$\varphi(\Lambda)$ has finite index in $\Gamma_L$.
\end{lemma}
\begin{proof}
The arithmetic-image theorem \cite[Theorem~4.1, pp.~174, 204]{PR}
makes $\varphi(\Lambda)$ arithmetic. It is therefore commensurable
with the arithmetic lattice stabilizer $\Gamma_L$; the inclusion
gives finite index.
\end{proof}

\begin{lemma}[From matrix families to level sets]\label{lem:grouptransfer}
Suppose $Q$ is integral on $L$ and a subgroup of finite index in
$\Gamma_L$ is a finite union of integer-coefficient matrix families
in a basis of $L$. Then every integral level on $L$ is a finite union
of polynomial families.
\end{lemma}
\begin{proof}
Apply the matrix families to representatives from
Lemma~\ref{lem:orbits}, using primitive representatives at zero.
Lemma~\ref{lem:content-reduction} completes the zero level with one
additional scalar parameter.
\end{proof}

\subsection{Ranks at most four}
\begin{proposition}\label{prop:low}
Theorem~\ref{thm:main} holds in ranks at most four.
\end{proposition}
\begin{proof}
A nondegenerate rank-one form is anisotropic. By hyperbolic splitting
(Lemma~\ref{lem:hyperbolic-splitting}) and lattice transfer
(Lemma~\ref{lem:lattice}), rationally similar integral models suffice.
In rank two the model is $UV$: nonzero levels give finitely many
divisor pairs, and the zero level is the union of the axes.

In rank three the model is
$UV-Z^2=\det\left(\begin{smallmatrix}U&Z\\Z&V\end{smallmatrix}\right)$.
Its zero level is $(U,V,Z)=(sa^2,sb^2,sab)$
\cite[Example~5]{Vas}. For $m\ne0$, classical binary reduction
\cite[Example~7, p.~983]{Vas} gives representatives
$\mathsf X=\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)$
with
\[
0<3a^2\le4|m|,\quad |b|\le|a|/2,\quad c=(m+b^2)/a\in\Z,
\]
or $a=c=0$ and $b^2=-m$. When $-m$ is a square, first use a
primitive isotropic vector to obtain
$\left(\begin{smallmatrix}0&b\\b&c\end{smallmatrix}\right)$,
with $|c|\le|b|$. If $c\ne0$, move it to the first diagonal entry
and reduce the off-diagonal entry modulo $c$; this gives the first
case. Thus the list is finite, computable, and covers this case too.
The maps $\mathcal V(\mathbf t)\mathsf X\mathcal V(\mathbf t)^{\mathsf T}$
therefore exhaust the level, using $46$ parameters each.

In split rank four the model is the determinant on $M_2(\Z)$.
For $m\ne0$, determinant-one row operations give the finite list
\[
H_{d,b}=\begin{pmatrix}d&b\\0&m/d\end{pmatrix},\qquad
d\mid |m|,\quad d>0,\quad 0\le b<|m/d|.
\]
Hence $\mathcal V(\mathbf t)H_{d,b}$ gives $46$ parameters per
family, as in the orbit method of \cite[Example~8]{Vas}.
At zero, every integer matrix of rank at most one is an outer product
$\left(\begin{smallmatrix}a\\b\end{smallmatrix}\right)(c\ d)$,
giving four parameters; see also \cite{GV}.

In rank four of Witt index one, write the rational form as
$uv+ax^2+by^2$. Then $\delta=-ab$ is not a square. Replace $Q,m$
by $-aQ,-am$ and set $U=-au$, $V=v$, $X=ax$, $Y=y$, giving
\[
UV-X^2+\delta Y^2
=\det\begin{pmatrix}U&X+Y\sqrt\delta\\X-Y\sqrt\delta&V\end{pmatrix}.
\]
Put $E=\Q(\sqrt\delta)$ and use the Hermitian lattice
\[
L_E=\left\{\begin{pmatrix}U&w\\\bar w&V\end{pmatrix}:
U,V\in\Z,\ w\in\OO_E\right\},\qquad q_E(\mathsf X)=\det\mathsf X,
\]
where the bar is quadratic conjugation, also for real $E$.
The action $\mathsf X\mapsto g\mathsf X\bar g^{\mathsf T}$ of
$\SL_2(\OO_E)$ preserves $L_E$ and is polynomial over $\Z$ in an
integral basis of $\OO_E$. Writing entries over $E$ in a rational
basis defines the restriction-of-scalars group $\Res_{E/\Q}\SL_2$,
whose rational points are $\SL_2(E)$. The action induces a surjective
homomorphism
\[
\varphi:\Res_{E/\Q}\SL_2\longrightarrow\SO(q_E)
\]
with kernel $\{I,-I\}$
\cite[Chapter~6, Theorem~7, and Chapter~9, pp.~80--81]{Knus}.
Over an algebraic closure it becomes the action
$(g,h):\mathsf X\mapsto g\mathsf Xh^{\mathsf T}$ on $M_2$;
its kernel is the diagonal $\{I,-I\}$, and both groups are
connected of dimension six, so the action is surjective.
Lemma~\ref{lem:spinindex} shows that
$\Gamma'_E=\varphi(\SL_2(\OO_E))$ has finite index in
$\Gamma_{L_E}$. Composing the polynomial group maps above with this
action and applying Lemma~\ref{lem:grouptransfer} proves the claim
on $L_E$. Lemma~\ref{lem:lattice} transfers it to the original lattice.
\end{proof}

Together, Section~\ref{sec:complete} and Proposition~\ref{prop:low}
prove the existence assertion in Theorem~\ref{thm:main};
Proposition~\ref{prop:effective-covers} supplies computability.

\subsection{The equations \texorpdfstring{$zt-x^2-y^2=\pm1$}{zt-x²-y²=±1}}\label{subsec:gaussian}
The Hermitian method already appears in Frisch--Vaserstein
\cite[Proposition~1]{FV2}, which gives a five-parameter family for
$zt=x^2+y^2$. For the two nonzero levels we use the classical
Hermitian action \cite[Chapter~9]{EGM} and the following explicit
orbit reduction.

\begin{proof}[Proof of Proposition~\ref{cor:gaussian}]
Put $R=\Z[i]$ and $g^*=\bar g^{\mathsf T}$. Associate $(x,y,z,t)$ with
\[
\mathsf X=\begin{pmatrix}z&w\\\bar w&t\end{pmatrix},\quad
w=x+iy,\qquad
R_{u,\eta}=\begin{pmatrix}0&u\\\bar u&\eta\end{pmatrix}.
\]
Writing $a=a_1+ia_2$ and similarly for $b,c,d$, the constraints
\eqref{eq:gaussian-parameters} say that
$g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\SL_2(R)$.
Direct multiplication identifies \eqref{eq:gaussian-plus-explicit}
with $\sigma gg^*$ and \eqref{eq:gaussian-minus-explicit} with
$gR_{e+if,\eta}g^*$. Their determinants are $1$ and $-1$.
The actions $\mathsf X\mapsto g\mathsf Xg^*$ and
$\mathsf X\mapsto g^*\mathsf Xg$ have the same orbits.

\emph{Level $1$.} The form $v\mapsto v^*\mathsf Xv$ is definite.
In the positive case choose a Gaussian integer vector of least
positive value $z$. Its coordinates have Gaussian gcd $1$, so it
extends to a determinant-one basis. Subtracting a Gaussian multiple
of its first vector from the second makes $|w|\le z/\sqrt2$.
Minimality gives $t\ge z$, so $1=zt-|w|^2\ge z^2/2$.
Thus $z=1$, $w=0$, $t=1$. Changing sign handles the negative case:
there are exactly two orbits, represented by $I$ and $-I$.

\emph{Level $-1$.} If $z\ne0$, the identity
\[
z(v^*\mathsf Xv)=|zv_1+wv_2|^2-|v_2|^2
\]
makes $(1-w,z)^{\mathsf T}$ isotropic; if $z=0$, use
$(1,0)^{\mathsf T}$. Dividing by a Gaussian gcd and completing to
a determinant-one basis gives $R_{u,t}$ with $u\in R^\times$.
Adding $\lambda$ times the first basis vector to the second changes
$t$ by $2\operatorname{Re}(\bar\lambda u)$, an arbitrary even integer.
A diagonal unit change changes $u$ by a sign. Thus the representatives
are $R_{u,\eta}$ with $u\in\{1,i\}$ and $\eta\in\{0,1\}$.
Since
\[
\mathcal U(i-1)R_{1,1}\mathcal U(i-1)^*=R_{i,1},
\]
three suffice. They are inequivalent: $R_{1,1}$ represents $1$,
whereas $R_{1,0}$ and $R_{i,0}$ represent only even integers; and
the upper-right entry of $gR_{1,0}g^*$ satisfies
$a\bar d+b\bar c\equiv ad+bc\equiv1\pmod{2R}$, so cannot equal $i$.
This proves both explicit descriptions.

Finally compose these orbit maps with a single polynomial
parametrization of $\SL_2(R)$ from \cite[Theorem~1.9]{LN}, expanding
each Gaussian parameter in the basis $1,i$. This gives exactly two
and three integer-coefficient polynomial families, respectively.
\end{proof}

Two families are necessary at level $1$. A polynomial map whose
integer values lie on this level satisfies the defining equation
identically, hence also over $\R$. Its first diagonal coordinate
$z$ never vanishes, since $zt=1+x^2+y^2>0$, so its sign is constant
on the connected parameter space $\R^N$. One family cannot
therefore contain integer points with both signs of $z$.

For $E=\Q(i)$, the discriminant has one prime divisor, so
Corollary~\ref{cor:single-imaginary-map} gives $13\,440$ integer
parameters for each of these two or three families. Using instead
Proposition~\ref{prop:effective-imaginary} gives a larger finite union
with at most $2800$ parameters per family. These bounds are not
optimized; they are much larger than the five parameters at level
zero in \cite[Proposition~1]{FV2}.

\subsection{Two rational hyperbolic planes}\label{subsec:two-planes}
The following complement improves the parameter bounds when two
hyperbolic planes are available. For the integral shape $x_1x_2+x_3x_4+q_0$, the finite-union assertion
is already discussed after \cite[Corollary~4]{Vas}. The following
argument extends it to forms splitting two planes only over $\Q$ and
to arbitrary lattices. A vector $x\in L$ is \emph{$Q$-unimodular}
if $B_Q(x,L)=\Z$.

\begin{proposition}\label{prop:two-hyperbolic}
Let $Q$ be a nondegenerate integral quadratic form in $n$ variables
of rational Witt index at least two. Every $X_m(Q)$ is a finite union
of polynomial families with at most $3n+80$ parameters each for
$m\ne0$, and $3n+81$ for $m=0$. If the Witt index is at least three,
the bounds improve to $3n-6$ and $3n-5$, respectively.
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:hyperbolic-splitting} and~\ref{lem:lattice},
use the integral model $Q=x_1x_2+x_3x_4+q_0$; when available,
split the third plane from $q_0$ as well. Put
$\Gamma=\SO(Q,\Z)$ and $y=(1,m,0,\ldots,0)$.
This vector is $Q$-unimodular. Vaserstein gives a polynomial map
$\Phi$ onto all $Q$-unimodular vectors of value $m$, with $3n+80$
parameters \cite[Corollary~4]{Vas}, or $3n-6$ with three planes
\cite[Proposition~3.4, p.~997]{Vas}.

Take finitely many $\Gamma$-orbit representatives $x_i$, using only
primitive vectors if $m=0$. Witt's extension theorem
\cite[Chapter~IV, \S1.5, Theorem~3]{Serre} gives rational isometries
$g_i x_i=y$. Choose $M_i\ge1$ such that $M_i g_i$ and $M_i g_i^{-1}$ are integral,
and put $\Gamma_i=\{\gamma\in\Gamma:\gamma\equiv I\pmod{M_i^2}\}$.
This subgroup has finite index, and
\[
g_i(I+M_i^2A)g_i^{-1}
=I+(M_i g_i)A(M_i g_i^{-1})
\]
shows that $g_i\Gamma_i g_i^{-1}\subseteq\Gamma$.
Choose left coset representatives $\gamma_{ij}$.
For $h\in\Gamma_i$, the vector
$g_i h x_i=(g_i h g_i^{-1})y$ is integral and $Q$-unimodular,
so it is a value of $\Phi$. Consequently the rational polynomial map
$\gamma_{ij}g_i^{-1}\Phi$ contains $\gamma_{ij}\Gamma_i x_i$
in its image and always has value $m$ under $Q$.
Lemma~\ref{lem:filter} extracts its integral values without adding
parameters. These maps exhaust the nonzero level; at zero,
Lemma~\ref{lem:content-reduction} adds one scalar parameter.
Lattice transfer preserves the bounds.

All choices are effective. Take the $\Omega_{\Z^n}$-representatives
from Appendix~\ref{sec:effective-orbits} and, if necessary, their
images under a determinant-$-1$ generator to obtain the $x_i$.
Generators of the integral isometry groups are computable
\cite{GSalg}. Enumeration of rational isometries finds the $g_i$,
and the finite images of $\Gamma$ modulo $M_i^2$ give the
representatives $\gamma_{ij}$.
\end{proof}

For forms of rank at least five and Witt index at least two,
Erovenko--Rapinchuk show that the integral special orthogonal groups
are products of finitely many cyclic subgroups \cite[Main Theorem]{ER};
their Witt-index-one case requires an additional finite place.
Rational Witt index one occurs in every
rank at least two, as $uv+z_1^2+\cdots+z_{n-2}^2$ shows.
The descent of Sections~\ref{sec:field}--\ref{sec:complete} treats
all such forms of rank at least five.

\section{Classification and constructive algorithms}\label{sec:decision}
The following leading-term obstruction extends the observation in
\cite[\S1]{LiuSarnak} and Vaserstein's Pell-equation example
\cite[Example~9]{Vas}.

\begin{lemma}[Anisotropic quadratic parts]\label{lem:anisotropic-families}
Let $q$ be a rational quadratic form in $r$ variables anisotropic
over $\Q$, let $\ell$ be a rational linear form, and let $d\in\Q$.
For $N\ge0$, every polynomial map
$\Phi\in\Q[t_1,\ldots,t_N]^r$ satisfying
$q(\Phi)+\ell(\Phi)+d=0$ on $\Z^N$ is constant.
\end{lemma}
\begin{proof}
The equality is a polynomial identity. If $e=\max_i\deg\Phi_i>0$, its
degree-$2e$ part is $q(H)=0$, where $H$ is the nonzero degree-$e$
homogeneous part of $\Phi$. Choose an integer tuple $t$ with
$H(t)\ne0$. Then $q(H(t))=0$, contradicting anisotropy.
\end{proof}

\begin{lemma}[Anisotropic indefinite levels in a congruence class]
\label{lem:anisotropic-infinite}
Let $q$ be an integral quadratic form anisotropic over $\Q$ and
indefinite over $\R$. For integers $m_0\ne0$, $D_0\ge1$ and $\eta\in\Z^r$,
the set $\{x\in\Z^r:q(x)=m_0,\ x\equiv\eta\pmod{D_0}\}$ is
empty or infinite.
\end{lemma}
\begin{proof}
Take a point $x_0$ in this set. By the real signature of $q$, the
orthogonal complement of $x_0$ contains a real vector on which $q$
has sign opposite to $m_0$. Rational approximation in this rational
subspace, followed by clearing denominators, gives $w\in\Z^r$
with $B_q(x_0,w)=0$ and $m_0q(w)<0$.
The positive integer $N_0=-m_0q(w)$ is nonsquare, since
$N_0=d^2$ would make $dx_0+m_0w$ a nonzero rational zero of $q$.
By the Pell theorem \cite[pp.~182--183]{LenstraPell}, choose a unit
$\lambda=a+c\sqrt{N_0}>1$ of norm $1$ in $\Z[\sqrt{N_0}]$.
Taking a positive power makes $\lambda\equiv1\pmod{D_0}$ in this
ring, since its reduction is a unit in a finite ring. Write
$\lambda^j=a_j+c_j\sqrt{N_0}$. Then
\[
x_j=a_jx_0+m_0c_jw,\qquad
q(x_j)=m_0(a_j^2-N_0c_j^2)=m_0,\qquad
x_j\equiv\eta\pmod{D_0}.
\]
These vectors are distinct because $x_0,w$ are independent and
the positive powers of $\lambda$ are distinct.
\end{proof}

\subsection{The classification}
\begin{theorem}[Quadratic polynomials]\label{thm:classification}
Let $f=Q+\ell+c\in\Z[x_1,\ldots,x_n]$ have degree at most two,
with $Q$ homogeneous quadratic and $\ell$ linear. If $Q=0$, its
integer zero set is a finite union of polynomial families. Otherwise
choose an integer basis whose last $s$ vectors span
$\operatorname{Rad}(Q)\cap\Z^n$, and write
\begin{equation}\label{eq:radical-form}
f(y,z)=g(y)+a\cdot z,\qquad g(y)=q(y)+b\cdot y+c,
\qquad (y,z)\in\Z^r\times\Z^s,
\end{equation}
where $q$ is nondegenerate, $a\in\Z^s$, $b\in\Z^r$ and $r+s=n$.
Put $Y=\{y\in\Z^r:g(y)=0\}$. Then the integer zero set of $f$
is a finite union of polynomial families if and only if
\[
a\ne0,\qquad\text{or}\qquad q\text{ is isotropic over }\Q,
\qquad\text{or}\qquad Y\text{ is finite}.
\]
The first condition means that $\ell$ is nonzero on the radical;
when it fails, the other two conditions are independent of the
adapted basis.
\end{theorem}
\begin{proof}
For $Q=0$, integer linear algebra gives either the empty set or
one affine integer family, including the constant-polynomial cases.
For $Q\ne0$, integer row and column reduction gives the adapted
basis in \eqref{eq:radical-form}.

If $a\ne0$, change the $z$-basis so that $a\cdot z=g_0z_1$, with
$g_0>0$ the gcd of its entries. For each residue vector
$\eta\in\{0,\ldots,g_0-1\}^r$ satisfying $g(\eta)\equiv0\pmod{g_0}$,
use unrestricted integer parameters $t$ and $\mathbf s$ in
\[
y=\eta+g_0t,\qquad
z_1=-g(\eta+g_0t)/g_0,\qquad
(z_2,\ldots,z_s)=\mathbf s.
\]
These have integer coefficients and exhaust the solutions.

Suppose $a=0$. Completing the square gives
$g(y)=q(y+\zeta)-c_0$, where $\zeta=G_q^{-1}b$ and
$c_0=q(\zeta)-c$. Choose $D_\zeta\ge1$ with $D_\zeta\zeta\in\Z^r$.
Then $u=D_\zeta(y+\zeta)$ identifies $Y$ with
\begin{equation}\label{eq:coset-level}
\{u\in\Z^r:q(u)=m_0,\quad
u\equiv D_\zeta\zeta\pmod{D_\zeta}\},\qquad
m_0=D_\zeta^2c_0\in\Z.
\end{equation}
For isotropic $q$, apply Theorem~\ref{thm:main} and
Lemma~\ref{lem:filter}. The residue substitutions make the
coefficients of $u-D_\zeta\zeta$ divisible by $D_\zeta$, so returning
to $y$ and adjoining the free $z$-coordinates gives the required
integer-coefficient families. For anisotropic $q$,
Lemma~\ref{lem:anisotropic-families} makes the $y$-coordinates of
every family constant. Hence a finite union exists exactly when
$Y$ is finite; use $\{y_0\}\times\Z^s$ for each $y_0\in Y$.
\end{proof}

\begin{remark}[Degenerate forms]\label{rem:degenerate-announcement}
Isotropy supplied by the radical is insufficient: $Q(x,y,z)=x^2-2y^2$
is isotropic, but $X_1(Q)$ is the product of an infinite Pell level
with $\Z$, so Lemma~\ref{lem:anisotropic-families} excludes a finite
polynomial cover. This qualifies the announcement in
\cite[p.~982]{Vas} if it is read as including degenerate forms.
\end{remark}

\begin{remark}[The introductory example]\label{rem:intro-obstruction}
The form $y^2+z^2-3x^2$ is anisotropic: a primitive integer zero
would satisfy $3\mid y,z$ by reduction modulo $3$, and the equation
would then force $3\mid x$. However,
\[
(x,y,0)\longmapsto(7x+4y+2,\,12x+7y+3,\,0)
\]
preserves \eqref{eq:exintro} and, starting at zero, produces
infinitely many solutions with strictly increasing first coordinate.
Lemma~\ref{lem:anisotropic-families} therefore rules out a finite
polynomial cover of \eqref{eq:exintro}.
\end{remark}

\subsection{Decision and construction}
\begin{proof}[Decision part of Theorem~\ref{thm:decision}]
Compute the data of Theorem~\ref{thm:classification}. The answer is
affirmative if $Q=0$, $a\ne0$, or $q$ is isotropic. To decide isotropy, diagonalize over $\Q$ and multiply by a
common denominator to obtain a form $\sum_{i=1}^r a_iX_i^2$,
with $a_i\in\Z\setminus\{0\}$.
Rank one is anisotropic; in rank two test whether $-a_1/a_2$ is a
rational square. In ranks three and four, it suffices to test
indefiniteness and local isotropy at the finitely many primes
$p\mid2\prod_i a_i$; the explicit local criteria use only finite
arithmetic with valuations and residue classes. In ranks at least
five, Meyer's theorem reduces the test to indefiniteness. See
\cite[Chapter~II, \S3; Chapter~III, \S1.2;
Chapter~IV, Theorems~6 and~8]{Serre}.

It remains to decide finiteness of $Y$ for anisotropic $q$ and
$a=0$. In \eqref{eq:coset-level}, $m_0=0$ gives at most the point
$y=-\zeta$. A definite form gives a bounded, hence finite, set.
Otherwise $m_0\ne0$ and $q$ is indefinite. Apply Grunewald--Segal's
decision procedure for a single quadratic equation \cite{GS81}
to $g(y)=0$.
An empty set gives an affirmative answer; a nonempty set is infinite
by Lemma~\ref{lem:anisotropic-infinite}, giving a negative answer.
\end{proof}

\begin{proposition}[Effective construction for isotropic forms]
\label{prop:effective-covers}
Given a nondegenerate isotropic integral quadratic form $Q$ and
$m\in\Z$, one can compute the polynomial families in
Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
Once isotropy is known, enumerating integer vectors finds a rational
isotropic vector; Lemma~\ref{lem:hyperbolic-splitting} then computes
a hyperbolic splitting. In rank at least five, make the sign choice
in Theorem~\ref{thm:high}, so the complementary form $q$, in $r$
variables, has positive index at least two, and find the orthogonal integral
vectors $w,h$ by rational search. To find the field in
Lemma~\ref{lem:field}, at stage $B$ test the first $B$
primes $P\equiv3\pmod8$ outside its prescribed finite exceptional
set and all nonzero vectors
$u+v\sqrt{-P}$ with $u,v\in\{-B,\ldots,B\}^r$.
That lemma guarantees termination. Compute the splitting over
$K=\Q(\sqrt{-P})$ by Lemma~\ref{lem:hyperbolic-splitting}.
The descent maps now follow by polynomial arithmetic, using
\cite[\S1, Proposition~1.5]{Vas} and every norm factor
$1\le c<P$. Formula~\eqref{eq:finalmaps}, divisor lists and residue
substitutions are therefore computable; the varying primes in the
coverage proof need not be found.

The rank-two, rank-three and split rank-four constructions are
already explicit. In nonsplit rank four, compute an integral basis
of $\OO_E$ and use \eqref{eq:real-word} for real $E$, or
Corollary~\ref{cor:single-imaginary-map} or
Proposition~\ref{prop:effective-imaginary} for imaginary $E$.
Compose these group maps with the Hermitian action and the finite
orbit lists computed in Appendix~\ref{sec:effective-orbits}.
Apply content reduction and lattice transfer
(Lemmas~\ref{lem:content-reduction} and~\ref{lem:lattice});
their residue substitutions are effective.
\end{proof}

\begin{proof}[Construction part of Theorem~\ref{thm:decision}]
The affine and radical constructions are explicit, and
Proposition~\ref{prop:effective-covers} handles isotropic $q$.
For anisotropic $q$, only finite $Y$ need be listed. The empty and
zero-level cases are immediate. In the definite case, replace $(q,m_0)$ by $(-q,-m_0)$ if needed
so that $G_q$ is positive definite. For $m_0>0$, Cauchy--Schwarz
gives $u_i^2\le2m_0(G_q^{-1})_{ii}$; enumerate this finite box and
test \eqref{eq:coset-level}. For $m_0<0$ there are no solutions.
Return to $y$, use the affine families $\{y_0\}\times\Z^s$, and
undo the integer basis changes. All output coefficients are integers.
\end{proof}

\appendix

\section{Effective polynomial parametrizations of groups}\label{sec:effective-groups}
Larsen--Nguyen prove polynomial parametrizability of $\SL_2(\OO_E)$
for imaginary quadratic $E$ \cite[Theorem~1.9]{LN}; their
Remark~1.10 suggests extracting a parameter bound. We give an
explicit recipe and count the moves in their proof. The group map
$\mathcal V$ in \eqref{eq:Vasmap} is obtained from the explicit
construction in \cite[\S1, Proposition~1.5]{Vas}.

\subsection*{The auxiliary polynomial matrix}
With $\mathcal U,\mathcal L$ as in Lemma~\ref{lem:rowword}, put
\[
J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
\Xi(x,y)=\begin{pmatrix}1-xy&x^2\\-y^2&1+xy\end{pmatrix}.
\]
Set $\mathcal W_4(\mathbf x)=\Xi(x_2,x_4)\Xi(x_1,x_3)\Xi(x_2,x_4)J$.
This is Vaserstein's $\Phi_4$ \cite[p.~989]{Vas}, with
$\mathcal W_4(1,0,0,1)=I$. Substitute
$\mathbf x=(1+z_5z_1,z_5z_2,z_5z_3,1+z_5z_4)$, write the resulting
entries as $w_{ij}$, and set
\[
\mathcal H(\mathbf z)=
\begin{pmatrix}w_{11}&z_5w_{12}\\w_{21}/z_5&w_{22}\end{pmatrix}.
\]
Since $w_{21}$ vanishes at $z_5=0$, the division is exact in
$\Z[\mathbf z]$. Thus $\mathcal H\in\SL_2(\Z[\mathbf z])$ and
$\mathcal H(0)=I$.

\begin{proposition}\label{prop:effective-imaginary}
Given an integral basis of $R=\OO_E$ for an imaginary quadratic
field $E$, one can compute finitely many polynomial maps whose
images exhaust $\SL_2(R)$ in integer basis coordinates. Each map
uses at most $10(216\nu+64)$ integer parameters, where $\nu$ is
the number of distinct prime divisors of $\operatorname{disc}(E)$.
\end{proposition}

A row $(a,b)\in R^2$ is primitive if $aR+bR=R$.
Write $\mu=|R^\times|$ and, for $x\ne0$, let $\mathrm e(x)$ be
the exponent of $(R/xR)^\times$, with $\mathrm e(x)=1$ for a unit.
We use the following precise arithmetic inputs.

\begin{lemma}[Carter--Keller]\label{lem:ck-exponents}
Suppose $aR,bR$ are nonzero coprime prime ideals and the residue
characteristic of $bR$ does not divide $\mu$. For each rational
prime $p_0$ ramified in $E$, there are $c\ne0$ and $\gamma\ge1$
such that
\[
bc\equiv-1\pmod{aR},\qquad
\gcd(\mathrm e(b),\mathrm e(c))=\mu\gamma,
\]
every prime divisor of $\gamma$ ramifies in $E$, and $p_0\nmid\gamma$.
\end{lemma}
\begin{proof}
This is \cite[Lemma~1.6]{LN}, with ideal $aR$ and unit $-1$.
The prime-ideal hypothesis also matches the printed statement of
\cite[Lemma~4]{CK}; the extension discussed in
\cite[Remark~1.7]{LN} is unnecessary here.
\end{proof}

For the initial prime-power step, we use the following specialization
of Morgan--Rapinchuk--Sury in place of \cite[Lemma~3]{CK}, the input
used in the proof of \cite[Theorem~1.9]{LN}.

\begin{lemma}[Morgan--Rapinchuk--Sury]\label{lem:mrs-prime-power}
If $(s,t)\in R^2$ is primitive, $s\ne0$, and $sR+\mu R=R$,
then at most three elementary operations take it to
$(a',\pi^\mu)$, where $a'\ne0$ and $\pi R$ is prime.
\end{lemma}
\begin{proof}
In \cite[Lemma~4.4]{MRS}, take $S$ to consist of the archimedean
places, write $s=\alpha r^\mu$ with $\alpha=s$, $r=1$, and choose
the exponent $m=1$. The condition on the primes dividing $\alpha$
is $sR+\mu R=R$; the required congruence
$m\equiv1\pmod{|(R/a'R)^\times|}$ is automatic. That lemma does
not require infinitely many units. Primitivity and the nonunit
$\pi^\mu$ imply $a'\ne0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:effective-imaginary}]
Use words in the nine polynomial matrix types
\[
\mathscr A=\{
\mathcal U(t),\mathcal L(t),J,J^{-1},-I,
\mathcal H(\mathbf z),\mathcal H(\mathbf z)^{-1},
\mathcal H(\mathbf z)^{\mathsf T},
\mathcal H(\mathbf z)^{-\mathsf T}\},
\]
with independent variables at each occurrence. This alphabet is
closed under inverse and transpose, up to parameter changes.
Compare matrices at cost $c$ if $N=XMY$ with
$|X|+|Y|\le c$, where $|X|$ denotes word length. For primitive rows,
the comparison is required for every pair of determinant-one
completions. Completions of the same row differ by one left
$\mathcal L$ factor. Thus each elementary operation, simultaneous
sign change, or move $(a,b)\mapsto(b,-a)$ costs at most two.
Costs add, and comparison with a word of length $d$ gives a word
of length at most $c+d$.

The polynomial moves of \cite[Propositions~1.3--1.5]{LN} have the
following costs in this alphabet:
\[
\begin{array}{@{}lcl@{}}
\text{Comparison of primitive rows}&\text{Cost}&\text{Source}\\ \hline
(1+ab,b^2c)\longleftrightarrow(1+ab,c)&5&\text{Proposition 1.3}\\
(1+ab,bc)\longleftrightarrow(1+ab,c)&23&\text{Proposition 1.4}\\
\operatorname{row}_1(A^n)\longleftrightarrow(a^n,b)&52&\text{Proposition 1.5}
\end{array}
\]
In the last row, $A\in\SL_2(R)$ has first row $(a,b)$ and
$n\ge0$. We justify the numerical costs and the explicit witnesses.

For the square-factor move choose $d,e$ with
$(1+ab)e-bcd=-a$ and put
\[
A_0=\begin{pmatrix}1+ab&b^2c\\d&1+be\end{pmatrix},\qquad
B_0=\begin{pmatrix}1+ab&c\\b^2d&1+be\end{pmatrix}.
\]
Both have determinant one, and direct multiplication gives
$A_0B_0^{\mathsf T}=\mathcal H(a,c,d,e,b)$ and
$B_0=\mathcal H(a,c,d,e,b)^{\mathsf T}JA_0J^{-1}$.
These identities hold also for $b=0$. Three letters and the two
completion changes give cost five.

For the factor move
\begin{equation}\label{eq:effective-factor}
(1+ab,bc)\longleftrightarrow(1+ab,c),
\end{equation}
use the prime choices and reciprocity argument of
\cite[Proposition~1.4]{LN}. Its replacements
$c\mapsto c+(1+ab)d$, $a\mapsto a+ce$,
$c\mapsto c+(1+ab)f$ use one elementary operation on each row,
six in total, and arrange $a\equiv-r^2\pmod c$. The final chain is
\[
\begin{split}
(1+ab,bc)&\longleftrightarrow(1-r^2b,bc)
\longleftrightarrow(1-r^2b,r^2b^2c)\\
&\longleftrightarrow(1-r^2b,c)
\longleftrightarrow(1+ab,c).
\end{split}
\]
It uses three elementary operations and the square-factor move
with parameters $(-r,rb,c)$, for total cost $9\cdot2+5=23$.
If $abc(1+ab)=0$, the rows either coincide or each reaches $(1,0)$
in at most two elementary operations, so the same bound holds.

For the power move, the proof of \cite[Proposition~1.5]{LN} uses
two factor moves, two sign changes, and one elementary operation,
giving $2\cdot23+2\cdot2+2=52$. To make its factorizations explicit,
set $\psi_{-1}=-1$, $\psi_0=0$, $\psi_{j+1}=T\psi_j-\psi_{j-1}$.
For $n\ge1$, the following pairs $(r,s)\in\Z[T]^2$ satisfy
$\psi_n=rs$, $r\mid\psi_{n-1}-1$, $s\mid\psi_{n-1}+1$:
\[
\begin{array}{c|cc}
n&r&s\\ \hline
2j&\psi_{j+1}-\psi_{j-1}&\psi_j\\
2j+1&\psi_{j+1}-\psi_j&\psi_{j+1}+\psi_j.
\end{array}
\]
These identities follow from the recurrence before evaluation in
$R$. Since $A^n=\psi_n(\operatorname{tr}A)A-\psi_{n-1}(\operatorname{tr}A)I$,
its first row $(a_n,b_n)$ has $b_n=brs$, $a_n\equiv-1\pmod r$,
$a_n\equiv1\pmod s$, after evaluating at $T=\operatorname{tr}A$.
Remove $s$, change sign, remove $r$, and change sign back; then
$a_n\equiv a^n\pmod b$ gives the final elementary operation.
Vanishing evaluated factors are covered by the degenerate cases of
\eqref{eq:effective-factor}; no division in $R$ is needed. The case
$n=0$ is immediate.

\emph{Arithmetic reduction.}
We first bound completions of primitive rows $(a^\mu,b)$ with $aR$
prime. By \cite[Theorem~3.3]{MRS}, a move $b\mapsto b+a^\mu t$
of cost two makes $bR$ prime with residue characteristic prime to
$\mu$. Write the ramified rational primes as $p_1,\ldots,p_\nu$.
Lemma~\ref{lem:ck-exponents} gives $c_i,\gamma_i$ with
\[
bc_i\equiv-1\pmod a,\qquad
\gcd(\mathrm e(b),\mathrm e(c_i))=\mu\gamma_i,\qquad
p_i\nmid\gamma_i.
\]
Every prime divisor of $\gamma_i$ is among the $p_j$, so
$\gcd(\gamma_1,\ldots,\gamma_\nu)=1$. Choose
$\sum_i h_i\gamma_i=1$, a completion $M$ of $(a,b)$, and put
\[
N_i=\begin{pmatrix}a&b\\c_i&(1+bc_i)/a\end{pmatrix}.
\]
For $h_i\ne0$, choose positive $s_i,t_i$ with
$t_i-s_i=\lambda_i:=\mu|h_i|\gamma_i$,
$\mathrm e(c_i)\mid s_i$ and $\mathrm e(b)\mid t_i$; the gcd
condition permits this. The rows $(a^{t_i},b)$ and
$(a^{s_i},c_i)$ each reach $(1,0)$ in two elementary operations.
The power comparison applied to $N_i$ and $N_i^{\mathsf T}$ makes
$N_i^{t_i}$ and $(N_i^{\mathsf T})^{s_i}$ words of length at most
$52+4=56$. Hence $N_i^{\lambda_i}$ has length at most $112$.
Two power comparisons, through the common row
$(a^{\lambda_i},b)$, transfer this to $M^{\lambda_i}$ at cost
$104$. Inversion handles negative $h_i$. Consequently
\[
M^\mu=\prod_{i=1}^{\nu}M^{\mu h_i\gamma_i}
\]
has length at most $216\nu$. One final power comparison and the
initial prime-producing move give $216\nu+54$ for every completion
of $(a^\mu,b)$. The same bound holds for $a=0$ or $a\in R^\times$,
where at most two elementary operations reduce the row to $(1,0)$.

For an arbitrary primitive row with nonzero coordinates, one
elementary operation makes its first coordinate nonzero and coprime
to $\mu R$, by the Chinese remainder theorem. Apply
Lemma~\ref{lem:mrs-prime-power} and then multiply by $J$ to obtain
$(\pi^\mu,-a')$. These four elementary operations and the move by
$J$ cost at most ten. Zero-coordinate cases take at most three
elementary operations. Thus every matrix in $\SL_2(R)$ is a word
of length at most $\ell_E=216\nu+64$.

The output algorithm simply enumerates all words of length at most
$\ell_E$ in $\mathscr A$, including the empty word, with independent
variables. Each letter has at most five ring parameters. Expanding
them in the given integral basis gives at most $10\ell_E$ integer
parameters and integer coefficients. Surjectivity was proved above;
none of its auxiliary arithmetic choices is needed to compute the maps.
\end{proof}

\begin{corollary}\label{cor:single-imaginary-map}
One can compute a single polynomial parametrization of $\SL_2(R)$
with $48(216\nu+64)$ integer parameters.
\end{corollary}
\begin{proof}
Use independent parameters in the block
\[
\mathcal P=\mathcal U(t_1)\mathcal L(t_2)
\mathcal U(t_3)\mathcal L(t_4)
\mathcal H(\mathbf z_1)\mathcal H(\mathbf z_2)^{-1}
\mathcal H(\mathbf z_3)^{\mathsf T}\mathcal H(\mathbf z_4)^{-\mathsf T}.
\]
Its $24$ ring parameters give a polynomial matrix whose image contains
$I$ and every letter of $\mathscr A$: all factors take the value $I$,
and the first four factors contain
\[
\begin{aligned}
J&=\mathcal U(-1)\mathcal L(1)\mathcal U(-1),&
J^{-1}&=\mathcal U(1)\mathcal L(-1)\mathcal U(1),\\
-I&=\mathcal U(1)\mathcal L(-2)\mathcal U(1)\mathcal L(-2).
\end{aligned}
\]
A product of $\ell_E$ independent copies of $\mathcal P$ contains
every word of length at most $\ell_E$, so is surjective. Expanding
its ring parameters gives $48\ell_E$ integer parameters.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Upper bounds on integer parameters per family; $n$ is the rank.
Here $\ell_E=216\nu+64$, where $\nu$ counts the distinct prime
divisors of $\operatorname{disc}(E)$ for the quadratic field $E$ in
the four-variable construction. Take the minimum over applicable
rows. The bounds are not optimized.}
\label{tab:cases}
\begin{tabular}{@{}lcc l@{}}
\toprule
Case & $m\ne0$ & $m=0$ & Construction\\
\midrule
Rank $2$ & $0$ & $1$ & Divisor pairs and axes\\
Rank $3$ & $46$ & $3$ & Vaserstein's models\\
Split rank $4$ & $46$ & $4$ & Row reduction\\
Rank $4$, real quadratic $E$ & $16$ & $17$ & Eight-factor word \cite{JZ}\\
Rank $4$, imaginary quadratic $E$ & $10\ell_E$ & $10\ell_E+1$ & Appendix~\ref{sec:effective-groups}\\
Rank $n\ge5$ & $5n+80$ & $5n+80$ & Uniform descent\\
Witt index at least $2$ & $3n+80$ & $3n+81$ & Proposition~\ref{prop:two-hyperbolic}\\
Witt index at least $3$ & $3n-6$ & $3n-5$ & Proposition~\ref{prop:two-hyperbolic}\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section{Effective reduction and orbit representatives}\label{sec:effective-orbits}
We give a short constructive form of classical integral reduction
that keeps a prescribed primitive first vector. It supplies the finite
candidate list for the orbit algorithm below and applies to definite
and indefinite forms alike. Integral congruence means $G\mapsto U^{\mathsf T}GU$ with
$U\in\GL_n(\Z)$.

\begin{lemma}[Gram matrices with a prescribed first vector]
\label{lem:effective-grams}
Given integers $n\ge1$, $\mathfrak d\ne0$ and $a$, one can compute
a finite set $\mathcal C_n(\mathfrak d;a)$ of symmetric integer
matrices with determinant $\mathfrak d$ and $(1,1)$-entry $a$ such
that, whenever $G_0$ is symmetric integral with $\det G_0=\mathfrak d$
and a primitive $v\in\Z^n$
satisfies $v^{\mathsf T}G_0v=a$, some $U\in\GL_n(\Z)$ satisfies
$Ue_1=v$ and $U^{\mathsf T}G_0U\in\mathcal C_n(\mathfrak d;a)$.
Here $e_1$ is the first coordinate vector.
\end{lemma}
\begin{proof}
Simultaneously construct a complete finite congruence list
$\mathcal C_n(\mathfrak d)$ without a prescribed first entry.
Dimensions zero and one are immediate, with the empty matrix
having determinant $1$. Complete $v$ to an integer basis;
subsequent changes fix its first vector.

If $a\ne0$, write $G=\left(\begin{smallmatrix}a&b^{\mathsf T}\\
b&G_1\end{smallmatrix}\right)$ and set
$G_*=aG_1-bb^{\mathsf T}$, whose determinant is
$a^{n-2}\mathfrak d$. Reduce $G_*$ to
$\mathcal C_{n-1}(a^{n-2}\mathfrak d)$ and reduce $b$ modulo
$|a|$ by adding multiples of $v$ to the other basis vectors.
These additions preserve $G_*$. Enumerating the residues and
retaining the integral matrices with
$G_1=(G_*+bb^{\mathsf T})/a$ gives the required list.

If $a=0$, integer column reduction gives
\[
\begin{pmatrix}0&\delta&0\\
\delta&a'&b'^{\mathsf T}\\0&b'&G_1\end{pmatrix},
\qquad \delta>0,\qquad \mathfrak d=-\delta^2\det G_1.
\]
Reduce $G_1$ to $\mathcal C_{n-2}(-\mathfrak d/\delta^2)$.
Adding multiples of $v$ reduces $a'$ modulo $2\delta$ and $b'$
modulo $\delta$, without changing $G_1$ or the first row.
Enumerate these residues and the finitely many $\delta^2\mid\mathfrak d$.

To close the induction, replace the eigenvalues of $G_0$ by their
absolute values, obtaining $G_+$ with determinant $|\mathfrak d|$
and $|x^{\mathsf T}G_0x|\le x^{\mathsf T}G_+x$.
Minkowski's theorem \cite[Chapter~I, Theorem~(4.4)]{Neukirch},
applied to the convex symmetric body
$G_+^{-1/2}[-2|\mathfrak d|^{1/(2n)},2|\mathfrak d|^{1/(2n)}]^n$
of volume $4^n$, gives, after division by content, a primitive $v$ with
$|v^{\mathsf T}G_0v|\le4n|\mathfrak d|^{1/n}\le4n|\mathfrak d|$.
Thus
\[
\mathcal C_n(\mathfrak d)
=\bigcup_{|a|\le4n|\mathfrak d|}\mathcal C_n(\mathfrak d;a).
\]
The prescribed lists use only lower-dimensional lists, so this
completes the induction and the algorithm.
\end{proof}

The Grunewald--Segal algorithms \cite{GSalg}, announced as
Algorithms~A1--A2 in \cite[p.~915]{GS79}, compute generators for
the full integer-point group of a rational matrix algebraic group,
and decide orbits in rational linear representations, returning a
group element carrying one vector to the other when one exists.
Their input includes the defining equations of a rational matrix
algebraic group $G$ and a subgroup $\Gamma$ of its integer-point
group $G(\Z)$, together with
a membership test for $\Gamma$ and an upper bound for
$[G(\Z):\Gamma]$. In both applications below we use the full group
$G(\Z)$ itself, namely $\GL_n(\Z)$ or $\Omega_L$. Thus the index
bound is $1$, and membership within $G(\Z)$ is automatic.

\begin{lemma}\label{lem:effective-orbits}
For a nondegenerate integral quadratic form on a specified lattice
$L$, one can compute finite lists meeting every $\Omega_L$-orbit
on each nonzero level and on the primitive zero level.
\end{lemma}
\begin{proof}
In a basis of $L$, write $Q(x)=\tfrac12x^{\mathsf T}G_0x$ and
$\mathfrak d=\det G_0$. Apply the orbit algorithm to
$\GL_n(\Z)$ acting on symmetric matrices by
$U\cdot S=U^{-\mathsf T}SU^{-1}$.
For each $G\in\mathcal C_n(\mathfrak d;2m)$, this decides whether
$U^{\mathsf T}G_0U=G$ and produces such a $U$ by inverting the
returned group element. Retain $Ue_1$. Lemma~\ref{lem:effective-grams} gives
all primitive orbits, including $m=0$. For $m\ne0$, include $c$
times the lists at $m/c^2$ for all positive $c$ with $c^2\mid m$,
as in Lemma~\ref{lem:content-reduction}.
\end{proof}

For the Hermitian model, put
$\Gamma'_E=\varphi(\SL_2(\OO_E))$ as in Section~\ref{sec:low}.
Apply the generator algorithm to the integral isometry group
$\Omega_{L_E}$. For $g\in\Omega_{L_E}$, membership in $\Gamma'_E$
is decidable: exclude determinant $-1$, and for determinant $1$
solve $\varphi(h)=g$ with $h\in\SL_2(E)$
in rational coordinates relative to an integral basis of $\OO_E$.
Since $\ker\varphi=\{\pm I_2\}$, this polynomial system has at
most two complex solutions. Exact elimination and factorization
over $\Q$ compute its rational solutions; integral coordinates
decide whether a lift lies in $\SL_2(\OO_E)$.

Lemma~\ref{lem:spinindex} gives finite index in $\Omega_{L_E}$.
Enumerate right cosets by multiplying known representatives by
the generators and their inverses, using
\[
\Gamma'_E\gamma_i=\Gamma'_E\gamma_j
\quad\Longleftrightarrow\quad
\gamma_i\gamma_j^{-1}\in\Gamma'_E.
\]
Stop when every retained representative has been processed.
Finite index guarantees termination, without a numerical index
bound. If $\gamma_i$ are these representatives and $v_j$ are the
vectors from Lemma~\ref{lem:effective-orbits}, then $\gamma_iv_j$
meet all required $\Gamma'_E$-orbits.

\end{document}